\documentclass[a4paper,11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=26mm,top=26mm,bottom=26mm,headheight=15pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage[final]{microtype}
\usepackage{booktabs,enumitem,needspace,fancyhdr,xcolor}
\definecolor{ink}{HTML}{162E3E}
\definecolor{link}{HTML}{135D64}
\usepackage[unicode=true,bookmarksnumbered=true,colorlinks=true,
 linkcolor=link,urlcolor=link,citecolor=link,
 pdftitle={Strict infrared decay, non-Gaussianity and rotational invariance in the critical three-dimensional Ising model},
 pdfauthor={guochen wang},
 pdfsubject={Unrefereed mathematical manuscript. Nearest-neighbour ferromagnetic Ising model.},
 pdfkeywords={Ising model, anomalous dimension, reflection positivity, random currents, scaling limits}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=1.8em,itemsep=2pt,topsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\allowdisplaybreaks[1]
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheorem{result}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[prop]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\as}{\asymp}
\newcommand{\calA}{\mathcal A}
\newcommand{\calE}{\mathcal E}
\newcommand{\calP}{\mathcal P}
\newcommand{\calQ}{\mathcal Q}
\newcommand{\calL}{\mathcal L}
\newcommand{\calS}{\mathcal S}

\newcommand{\crit}{\beta_{\mathrm c}}
\newcommand{\Gc}{G_{\mathrm c}}
\newcommand{\Jc}{J_{\mathrm c}}
\newcommand{\Fc}{F_{\mathrm c}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\cum}{\operatorname{cum}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\paperdate}{16 December 2026}
\begin{document}
\thispagestyle{first}
\begin{center}
{\color{ink}\fontsize{20}{24}\selectfont\bfseries Strict infrared decay, non-Gaussianity and\\[3pt]
rotational invariance in the critical\\[3pt]
three-dimensional Ising model\par}
\vspace{6pt}
{\large guochen wang\par}
\vspace{1pt}
{\small Generated by OpenAI Codex\par}
\vspace{1pt}
{\small\paperdate\par}
\end{center}

\begin{abstract}
For the zero-field nearest-neighbour ferromagnetic Ising model on $\Z^3$, we propose a proof that $G_{\crit}(x)\le C(1+\norm{x}_\infty)^{-1-\delta}$ for some $\delta>0$. In particular the anomalous dimension is strictly positive if it exists. A small logarithmic derivative of an averaged spectral quantity would force a Coulomb covariance after rescaling. A four-current inequality of Huang then gives a lower bound on the magnitude of a connected four-point function along the same sequence. With three insertions fixed on a line, reflection positivity makes this lower bound incompatible with the Coulomb covariance. The argument requires no joint scaling limit.

We also give a proof of the all-scale fourth-cumulant bound proposed by Nihilist Narwhal, using a planar cut and noisy observations in one open half-space. This leads to a lower bound on the unaveraged logarithmic spectral slope at every sufficiently large scale and to a comparison for quartets with unequal separations.

Independently, we propose a proof of rotational invariance of every subsequential field limit, even for varying $0\le\beta_R\le\crit$. Its moment densities are real analytic at separated points. A complex-angle argument gives a finite angular Fourier expansion at each order. Reflection positivity makes the maximal frequency convex in the order of the moment, which excludes all nonconstant modes. We do not establish the existence of a scaling exponent or the uniqueness of the limiting field.
\end{abstract}

\smallskip
\noindent{\small\textbf{Status and provenance.} The submitting contributor proposed the research direction. OpenAI Codex developed the arguments, wrote this unrefereed manuscript and produced the Lean proof of Theorem~\ref{power}. No part of this contribution has been checked and understood by a human. No institutional endorsement or priority is claimed. See Sections~\ref{intro} and~\ref{notes} for prior work and scope.\par}
\medskip
\noindent{\small\textbf{2020 Mathematics Subject Classification.} 82B20, 82B27, 60K35.\par}
\noindent{\small\textbf{Keywords.} Critical Ising model, anomalous dimension, reflection positivity, random currents, scaling limits, rotational invariance.\par}

% --- guide ---
\bigskip
\noindent{\color{ink}\large\bfseries Guide to the proofs}\par
\smallskip
\begingroup
\small\renewcommand{\arraystretch}{1.24}
\noindent\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Result & Main argument & Sections \\
\midrule
\hyperref[power]{Theorem A} & Strict power bound from a single sequence & \ref{spectral}--\ref{strict}\\
\hyperref[ng]{Theorem B} & Plane prediction, deletion and fourth cumulants & \ref{planes}--\ref{conclusions}\\
\hyperref[slope]{Theorem C} & Pointwise spectral slope at criticality & \ref{strict}, \ref{conclusions}\\
\hyperref[density]{Theorem D} & Analytic densities and rotation of the field law & \ref{regular}--\ref{angular}\\
\hyperref[dilation]{Consequences} & Uniform comparisons and conditional scaling & \ref{dilation}\\
\bottomrule
\end{tabular*}
\par\smallskip
\noindent The strict power proof does not require the all-scale fourth-cumulant estimate. The rotation argument uses only elementary lattice estimates from the first part and can be read independently of the other three results.\par
\endgroup
\clearpage
% --- end guide ---
% --- intro ---
\section{Introduction}\label{intro}

At criticality the infrared bound permits a spin correlation of order $1/|x|$ in three dimensions. Even a decay of order $1/(|x|\log |x|)$ would have the same logarithmic exponent. Our first goal is to rule out \emph{all} decay rates of the form $|x|^{-1+o(1)}$ for the cubic nearest-neighbour model. We also ask how close to the free-field law a two-point function can be over a single range of scales, and whether the full distribution of a non-Gaussian limit can retain a preferred lattice direction.

We work on $\Z^3$ with spins $S_x\in\{-1,1\}$. In a finite volume the law is proportional to
\[
 \exp\left(\beta\sum_{\{x,y\}:\,\norm{x-y}_1=1}S_xS_y\right)
\]
with both endpoints in the volume. Each edge is counted once. There is no external field. We write $\av{\cdot}_\beta$ for the free infinite-volume state and $\crit$ for the usual critical inverse temperature, defined by the onset of spontaneous magnetization. For the nearest-neighbour model in dimension three the state at $\crit$ is unique \cite[Theorem 1.2 and Corollary 1.5]{ADS}. We use free exhaustion throughout. Put $|x|=\norm{x}_\infty$, $\Lambda_R=\{x\in\Z^3: |x|\le R\}$ and
\[
 G_\beta(x)=\av{S_0 S_x}_\beta,\qquad
 X_{\beta,R}=\sum_{x\in\Lambda_R}G_\beta(x),\qquad
 B_{\beta,R}=\sum_{x\in\Lambda_R}G_\beta(x)^2 .
\]
We use $X_R=X_{\crit,R}$, $g_R=X_R/R^3$ and $\Gc=G_{\crit}$. A two-site argument is allowed, as in $G_\beta(x,y)=G_\beta(y-x)$. All scale parameters are real and at least one unless specified otherwise.

\subsection{Statements}

\begin{result}[Strict power bound]\label{power}
There are $\kappa\in(0,1)$ and $C<\infty$ such that, for $0\le\beta\le\crit$ and $1\le r\le R$,
\begin{align}
 B_{\beta,R}/B_{\beta,r}&\le C(R/r)^{1-\kappa},\label{powerB}\\
 X_{\beta,R}&\le C R^{2-\kappa/2},\qquad
 G_\beta(x)\le C(1+|x|)^{-1-\kappa/2}.\label{powerG}
\end{align}
In particular, if $\Gc(ne_1)=n^{-1-\eta+o(1)}$, then $\eta\ge\kappa/2>0$. Without assuming this asymptotic one still has
\[
 \liminf_{n\to\infty}\left(-\frac{\log\Gc(ne_1)}{\log n}-1\right)\ge\kappa/2 .
\]
\end{result}

\noindent\textbf{Lean formalization.} In Lean 4.34.1, \texttt{CubicIsing.theoremA} proves the statement of Theorem~\ref{power} by a separate discrete argument. The formalization does not cover all intermediate steps below, Theorems~\ref{ng}--\ref{density}, or the existence of $\eta$. The \href{https://github.com/wangguochen314/ising-theorem-a-lean/tree/c9fe806f6fa561e87e84f6545dc1d9b7a61ebab2}{source archive and reproduction instructions} are available at \href{https://github.com/wangguochen314/ising-theorem-a-lean}{\texttt{github.com/wangguochen314/ising-theorem-a-lean}} (commit \texttt{c9fe806f6fa5}).

Theorem~\ref{power} is proved in Sections~\ref{spectral}--\ref{strict}. It is independent of the plane prediction, noisy observation and continuum random field arguments in the later sections. The proof follows a single sequence of subcritical temperatures and radii. In particular, no critical pointwise Fourier series is used there.

For four centred variables define $J=-\cum_4/2$, with the convention
\begin{equation}\label{Jdef}
 2J(A_1,A_2,A_3,A_4)
 =\sum_{ij\mid kl}G(A_i,A_j)G(A_k,A_l)
      -\av{A_1A_2A_3A_4}.
\end{equation}
Here $G(A,B)=\av{AB}$ and the sum is over the three unordered pairings. A site stands for its spin, a vector $f$ for $S(f)=\sum_x f_x S_x$. We use $\Jc$ at criticality.

\Needspace{8\baselineskip}
\begin{result}[Fourth cumulants]\label{ng}
At the critical point the following statements hold.
\begin{enumerate}
\item For every $K>0$ there exist $c_K>0$ and $R_K<\infty$ such that
\begin{equation}\label{allscale}
 \Jc(x_1,x_2,x_3,x_4)\ge c_K g_R^2
 \quad\text{if }R\ge R_K,\qquad\diam\{x_i\}_{i=1}^4\le KR .
\end{equation}
\item Uniformly in all four sites, allowing coincidences,
\begin{equation}\label{configs}
 \Jc(x_1,x_2,x_3,x_4)\as\min_{ij\mid kl}\Gc(x_i,x_j)\Gc(x_k,x_l).
\end{equation}
\item Define $\Phi_R(f)=(R^3 X_R)^{-1/2}\sum_x f(x/R)S_x$. The laws form a tight family in the strong topology of $\calS'(\R^3)$. For any four nonzero, nonnegative smooth compactly supported functions $f_i$,
\begin{equation}\label{tests}
 \liminf_{R\to\infty}\big[-\cum_4(\Phi_R(f_1),\ldots,\Phi_R(f_4))\big]>0 .
\end{equation}
Every subsequential limit of these fields is non-Gaussian.
\end{enumerate}
\end{result}

Parts (i) and (iii) are results \emph{previously proposed} in \cite[Theorems 1 and 2]{NN}. We supply an argument with an exact planar prediction formula. Part (ii) covers, in particular, a cluster of three sites much closer to each other than to the fourth. The comparison constants there are independent of that ratio of distances.

Write $\Fc$ for the continuous representative away from the origin of the density of the critical covariance on the frequency torus, with respect to normalized Haar measure. Its construction, including the regularity needed below, is given in Section~\ref{criticaldensity}. Set
\begin{equation}\label{slopedef}
 a(R)=R^{-2}\Fc(e_1/R),\qquad
 s(R)=-\frac{\mathrm d\log a(R)}{\mathrm d\log R}.
\end{equation}

\begin{result}[A bound at each scale]\label{slope}
There exist $\delta,\gamma>0$ and $R_0<\infty$ such that
\begin{align}
 s(R)&\ge\delta &&(R\ge R_0),\label{gap}\\
 c(R/r)^{1+\gamma}\le X_R/X_r&\le C(R/r)^{2-\delta}
        &&(1\le r\le R),\label{twoscale}\\
 c|x|^{-3/2}\le\Gc(x)&\le C|x|^{-1-\delta} &&(x\ne0).\label{point}
\end{align}
If the axial exponent in Theorem~\ref{power} exists, then
$\delta\le\eta\le 1/2$, and $(\log R)^{-1}\int_1^R s(t)\,\mathrm dt/t\to\eta$.
\end{result}

The bound \eqref{gap} excludes sequences of isolated radii at which the slope approaches zero, even after a long interval of faster decay. A bound on $a(R)$ from the microscopic scale alone cannot do this. Multiplying every spin observable by the same constant leaves $s$ unchanged. We do not prove that $s$ has a limit or is invariant under arbitrary changes of a renormalization prescription.

\Needspace{12\baselineskip}
\begin{result}[Separated correlations and rotations]\label{density}
Let $0\le\beta_R\le\crit$ be arbitrary, put $w_R=X_{\beta_R,R}/R^3$ and define
\[
 \Phi_{\beta_R,R}(f)=R^{-3}w_R^{-1/2}\sum_x f(x/R)S_x .
\]
The laws are tight as in Theorem~\ref{ng}. Along any field-convergent sequence with $R\to\infty$, the limiting moment measures have real-analytic densities $P_k$ on configurations of distinct points $\mathbf u=(u_1,\ldots,u_k)$. There
\[
 w_R^{-k/2}\av{\prod_{i=1}^k S_{\lfloor R u_i\rfloor}}_{\beta_R}
       \ \longrightarrow\ P_k(\mathbf u)
\]
locally uniformly. Every $P_k$ is invariant under simultaneous orthogonal transformations of the points. The limiting field law is invariant under the Euclidean group.

When $\beta_R=\crit$ throughout, the moment measures have no additional terms on the diagonals. At every distinct quadruple,
\begin{equation}\label{continuumJ}
 0<\min_{ij\mid kl} P_2(u_i,u_j)P_2(u_k,u_l)
 \as \sum_{ij\mid kl}P_2(u_i,u_j)P_2(u_k,u_l)-P_4(\mathbf u).
\end{equation}
\end{result}

Qiu \cite[Section 7, question 2]{Q} asks about rotational invariance and conformal covariance of higher spin correlations in three dimensions. Theorem~\ref{density} addresses the rotation part of that question. The rotation assertion has a proof independent of Theorems~\ref{power}--\ref{slope}. It uses the two-point estimates in Section~\ref{spectral}, the binary switching and pairing bounds of Section~\ref{binary}, and the elementary moment estimate \eqref{fieldbound}. Section~\ref{regular} proves analyticity at distinct points. Section~\ref{ordered} obtains simultaneous complex-time estimates even with a $1/r$ bound at large distances. In Section~\ref{angular} a complex-angle estimate and reflection positivity then exclude every nonconstant angular mode. The critical sign assertion \eqref{continuumJ} uses the longer fourth-cumulant proof.

\subsection{Background and division of the argument}

For a geometric account of the three-dimensional scaling-limit problem see \cite[Section 11]{Aiz}. Numerical conformal bootstrap gives $\Delta_\sigma$ close to $0.51815$ \cite{KPSV}, corresponding to $\eta$ close to $0.0363$ under the usual identification of the scaling field. Reehorst \cite{R} gives certified exclusions under explicit CFT spectrum assumptions. Kai \cite[Theorem 1]{Kai} reports positive intervals for $\eta$ under stated bootstrap, resummation, interval Monte Carlo and consistency inputs. The question here concerns a direct spatial inequality for the infinite-volume lattice correlations. We assume neither a power law nor a conformal description. Duminil-Copin and Panis \cite[Theorems 1.3 and 1.5]{DP} obtained a lower estimate on correlations and the bound $\eta\le 1/2$ if the exponent exists. The upper endpoint of our interval is theirs.

In continuum field theory the Jost--Schroer--Pohlmeyer theorem links a free two-point function to a free field under axiomatic hypotheses \cite[Proposition 15.13]{FFS}. Our use of a free covariance is more restricted. A single three-dimensional Coulomb limit forces a vanishing test against the Laplacian of a function off a line. A logarithmic cutoff and three fixed spins suffice to make this incompatible with a fourth-cumulant lower bound. This does not require reconstruction of a quantum field theory. Qiu \cite[Theorem 4.3]{Q} proves a general rotational invariance statement for two-point limits. For the near-saturation sequences of interest here, axial and diagonal reflection positivity alone identify the precise limiting covariance.

The finite four-current inequality in Section~\ref{currents} comes from Huang \cite[Sections 2--4]{H}, who proposed non-Gaussian limits along an unbounded family of scales. Nihilist Narwhal \cite{NN} proposed the uniform-in-scale extension. Both are recent, primarily AI-generated preprints. We derive the ingredients we use from those works, so their unverified global conclusions need not be taken as hypotheses. The long argument uses the following steps.
\begin{enumerate}
\item Plane prediction gives spatial two-point comparisons and control of the mass on lower-dimensional sets (Section~\ref{planes}).
\item A hypothetical small quartet at scale $R$ controls losses when random-current components are deleted. A comparison between exact and noisy prediction follows from this control (Sections~\ref{endpoint} and~\ref{noise}).
\item The limiting covariance has a single longitudinal decay rate at each nonzero transverse frequency. Cubic symmetry then forces a Coulomb kernel (Section~\ref{transfer}).
\item A descent over radii and two applications of the four-current inequality prove \eqref{allscale} (Section~\ref{propagation}). Section~\ref{conclusions} establishes the remaining parts of Theorem~\ref{ng}. Theorem~\ref{slope} uses the obstruction from Section~\ref{strict}, now with \eqref{allscale} available on every sequence.
\end{enumerate}

\paragraph{Conventions.}
The relations $\lesssim$ and $\as$ allow constant factors independent of the varying scales, volumes, points and temperatures under discussion. Constants with subscripts can depend on the indicated fixed parameters. Write $\dd_*p=(2\pi)^{-m}\dd^mp$ in dimension $m$, both on $\T^m=[-\pi,\pi]^m$ with identified faces and on $\R^m$. Our Fourier phase is $e^{-ip\cdot x}$. The Euclidean norm is $\norm{\cdot}_2$. The notation $A\preceq B$ refers to quadratic forms. Inequalities between entries are stated separately.
% --- end intro ---
% --- spectral ---
\section{Two-point estimates below criticality}\label{spectral}

For the short argument take $0\le\beta<\crit$ and drop the temperature subscript. All bounds in this section are uniform in this interval. Free moments exist by ferromagnetic monotonicity, recalled in Section~\ref{binary}. For any fixed finite list of sites they increase to the critical free moments as $\beta\uparrow\crit$. Indeed, each free moment is the supremum over finite volumes of continuous increasing functions, so the two increasing limits commute. Subcritical summability follows from sharpness \cite[Theorem 2.1, item 2]{DT}. The theorem gives this for the positive-field limit, which dominates free even moments. Indeed a common auxiliary spin with nonnegative bonds realizes nonnegative fields on even products, and the comparison follows by bond monotonicity before taking limits. In particular
\[
 F(q)=\sum_{x\in\Z^3}G(x)e^{-iq\cdot x},\quad
 f(t)=F(te_1),\quad b(m)=G(me_1),\quad E(t)=2(1-\cos t)
\]
are well defined. We use the lattice reflection estimates of \cite[Section 5]{AD}. Details are given because the tilted frequency and the reciprocal of the transform both enter the argument.

\subsection{Reflection and positive mixtures}\label{mixture}

If $\theta$ is reflection across a lattice plane perpendicular to a coordinate axis or to $e_i\pm e_j$, then
\begin{equation}\label{rp}
 [U,U]_\theta=\av{\overline U\,\theta U}\ge0
\end{equation}
for local observables supported in one closed half-space. Here $\theta U$ evaluates $U$ on the reflected spins. In a symmetric finite free volume, conditioning on the spins of the plane makes the two strict halves independent and gives reflected conditional laws. No nearest-neighbour bond jumps over the plane. The same inequality holds for an axis-normal plane midway between adjacent layers. In that case expand each crossing bond as $\cosh\beta(1+\tanh\beta\,S_x S_{\theta x})$. Every term is a nonnegative multiple of an absolute square after summation on the two halves. Increasing the symmetric volumes proves \eqref{rp} in the free state.

The covariance matrix on any finite subgraph with couplings in $[0,\crit]$ is bounded below by $c_0 I$ with $c_0=\tfrac12\operatorname{sech}^2(6\crit)$. Conditional on one parity class, the other spins are independent with variances at least $\operatorname{sech}^2(6\crit)$. Average the two conditional-variance lower bounds for any linear combination. In infinite volume this proves $F(q)\ge c_0$, by continuity and Fourier inversion against trigonometric polynomials.

\begin{lem}[Coordinate and diagonal spectra]\label{speclem}
Fix all coordinates of $q$ but $t=q_i$. Then $F$ is a positive mixture of
\begin{equation}\label{kernel}
 \frac{1-\lambda^2}{(1-\lambda)^2+\lambda E(t)},\qquad 0\le\lambda<1 .
\end{equation}
For two different indices $i,j$, the same statement holds for
\begin{equation}\label{alias}
 F^\sharp(q)=F(q)+F(q+\pi(e_i+e_j)),\qquad t=q_i+q_j\ \text{or}\ q_i-q_j,
\end{equation}
keeping the other combination and the remaining coordinate fixed. Each reciprocal is increasing and concave in $E(t)$.
\end{lem}

\begin{proof}
For the plus sign, $F^\sharp$ retains precisely $x_i+x_j=2m$, with double weight. Write $l=(x_i-x_j)/2$, and let $k_m$ denote the undoubled sum over that layer, with phase $e^{-i((q_i-q_j)l+q_k x_k)}$ for the remaining coordinate $k$. The sequence is real and even by lattice symmetries. Reflection in $x_i+x_j=c$ acts by $(x_i,x_j)\mapsto(c-x_j,c-x_i)$. It leaves $l$ unchanged.

Apply \eqref{rp} to linear combinations of transverse plane waves on layers $2a$, $a\ge0$, using an increasing square of transverse sites and dividing each wave by the square root of its cardinality. At any fixed displacement the fraction of overlapping sites tends to one. Summability therefore permits passage to the limit. At $c=0$ and $c=-1$ respectively one obtains
\begin{equation}\label{hankel}
 (k_{a+b})_{a,b\ge0}\succeq0,\qquad (k_{a+b+1})_{a,b\ge0}\succeq0 .
\end{equation}
In the second case the reflected layer of $2a$ is $-2-2a$, so the offset in the index $m$ is exactly one. Reversing $x_j$ treats the minus sign, as the two shifted frequencies then agree modulo $2\pi$. For a coordinate direction use the layers $x_i=a$ and planes $x_i=0,-1/2$ to get the same two matrices for the ordinary transverse transform.

For either sequence put $\calL(t^m)=k_m$ for $m\ge0$. The matrices give $\calL(P^2),\calL(tP^2)\ge0$ for real polynomials. The sequence $u_j=\calL(t^{2j}P^2)$ is bounded and satisfies $u_{j+1}^2\le u_j u_{j+2}$. Hence $u_1\le u_0$, including when $u_0=0$. Multiplication by $t$ is thus a positive contraction on the Hilbert completion modulo null vectors. Its spectral measure at the constant polynomial represents $k_m$ as moments on $[0,1]$. Since $\sum_m |k_m|<\infty$, the measure has no atom at one and summing the geometric series is legitimate. For the tilted sum incorporate the factor two in the measure. This proves the mixture formulas.

A positive mixture $g(z)$ of functions $(b+cz)^{-1}$ with $b>0,c\ge0$ satisfies $gg''\ge2(g')^2$ for $z>0$ by Cauchy--Schwarz. Thus $(1/g)''\le0$. Monotonicity and continuity give the endpoint statements.
\end{proof}

It follows that $F$ decreases in each absolute coordinate up to $\pi$, and $t^2 f(t)$ increases on $(0,\pi]$, since $E(t)/t^2$ decreases there. All monotonicities in this paper allow equality.

\subsection{From spectra to sums}\label{compare}
For later use we prove the estimates
\begin{align}
 b(\norm{x}_1)&\le G(x)\le b(|x|)\le C X_{|x|}/|x|^3 &&(x\ne0),\label{mms}\\
 f(\norm q_1)-C&\le F(q)\le f(|q|) &&(0<|q|\le1/3),\label{sand}\\
 F(q)&\as f(|q|)\as X_{1/|q|} &&(0<|q|\le1),\label{fx}\\
 F(q)&\as 1 &&(1\le|q|\le\pi),\label{high}\\
 X_t&\le C(t/r)^2 X_r &&(t\ge r\ge1).\label{slide}
\end{align}
Here and in this section $X_r$ denotes $X_{\beta,r}$ at the temperature being used.

For \eqref{mms}, the upper comparison and monotonicity of $b$ follow by inverting the nonnegative coordinate-layer moments in the transverse variables. For the lower comparison, replace two nonnegative coordinates $(a,b')$ by $(a+b',0)$ by reflecting the point across $x_i-x_j=a$. The point before reflection and the origin lie on the same closed side. Conditional on the plane, their covariance is nonnegative, while for the reflected point it is zero. Their conditional means are unchanged under reflection. This proves the desired comparison, first in symmetric boxes, then in infinite volume. To see the conditional covariance sign even for mixed boundary fields, take two independent copies and condition on their disagreement set. On that set the first copy has zero field and doubled ferromagnetic bonds, because all bonds to the agreement set cancel. Now use
$2\Cov(S_u,S_v)=\E[(S_u-S'_u)(S_v-S'_v)]$ and nonnegativity of zero-field pairs. Two merges after taking absolute coordinates give the lower comparison. Finally sum it over a cube of radius $|x|/3$.

For $|q|\le1/3$, merge two absolute entries $u,v$ into $u+v,0$. At fixed sum this increases $|u-v|$ to $u+v\le1$, hence decreases $F^\sharp$. At the old point both entries are at most one, so its shifted term is at most $F(q)$ by coordinate monotonicity. Two merges give
\[
 F(q)\ge \tfrac14 f(\norm q_1)\ge\tfrac1{36} f(|q|).
\]
Since $\int_{\T^3}F(q)\dd_*q=G(0)=1$, this bounds $f(1/3)$ uniformly. Hence all frequencies with $|q|\ge1/3$ are bounded above, including the shifted terms in both merges. Using the two merges again with this additive error proves \eqref{sand}. The bound $F\ge c_0$ supplies the lower bound at high frequencies.

For integer $n\ge1$ let $w_n=\ind_{\Lambda_n}*\ind_{\Lambda_n}/|\Lambda_n|$. It is at least $1/8$ on $\Lambda_n$, at most one and supported in $\Lambda_{2n}$. Its Fourier transform is nonnegative, has integral one, is at most $C n^3$ and is at least $c n^3$ for $|q|\le c_1/n$ with small fixed $c_1$. Coordinate monotonicity and the increase of $t^2f(t)$ give
\begin{equation}\label{envelope}
 F(q)\le f(1/r)\max\{1,(r|q|)^{-2}\},\qquad q\in\T^3\setminus\{0\}.
\end{equation}
Integrating against $\widehat w_n$ with $r=n$ proves $X_n\lesssim f(1/n)$ since $|q|^{-2}$ is locally integrable. For the reverse inequality take $m=\lfloor n/2\rfloor$ when $n\ge2$ and integrate $\widehat w_m F$ on $|q|\le c_2/n$. The lower frequency comparison gives $X_n\ge\sum_x w_m(x)G(x)\gtrsim f(1/n)$. Bounded $n$ are covered by the uniform estimates. Rounding between consecutive integers uses monotonicity and $f(1/(2r))\le4f(1/r)$. This proves \eqref{fx} and \eqref{slide}.

\subsection{A bubble integral and a slope}\label{history}
For $R\ge1$ set
\begin{equation}\label{aT}
 a_\beta(R)=\frac{f(1/R)}{R^2},\qquad
 T_\beta(R)=\frac1R\int_0^R a_\beta(u)^2\dd u,\qquad
 D_\beta(R)=1-\frac{a_\beta(R)^2}{T_\beta(R)} .
\end{equation}
Extend $a_\beta$ constantly to $[0,1]$. It is decreasing and $a_\beta(1)\as1$. In particular $D_\beta\ge0$. Differentiation for $R>1$ gives
\begin{equation}\label{avgD}
 D_\beta(R)=-\frac{\mathrm d\log T_\beta(R)}{\mathrm d\log R}.
\end{equation}
The integral is linked to the truncated bubble by
\begin{equation}\label{bubble}
 B_{\beta,R}\as R T_\beta(R).
\end{equation}
Indeed the integral is comparable to $\sum_{1\le n\le R} n^{-4}X_n^2$ by \eqref{fx} and monotonicity with bounded ratios at a doubling. Each shell $|x|=n$ contributes at most $C n^{-4}X_n^2$ to $B_{\beta,R}$ by \eqref{mms}. The origin is absorbed at $n=1$. For the reverse inequality, weighted Cauchy--Schwarz gives
\[
 X_n^2\le\left(\sum_{|x|\le n}(1+|x|)^{-1}\right)
           \sum_{|x|\le n}(1+|x|)G(x)^2
 \le C n^2\sum_{|x|\le n}(1+|x|)G(x)^2 .
\]
Sum with weights $n^{-4}$ and use $\sum_{n\ge1\vee|x|}n^{-2}\le C/(1+|x|)$.

Let $s_\beta(R)=-\mathrm d\log a_\beta(R)/\mathrm d\log R$ for $R>1$. In the mixture for $f$ divide by $f(1)$, absorbing the kernel at $1$ into a probability measure $\mu$. Thus
\begin{equation}\label{normalized}
 \frac{f(q)}{f(1)}
 =\int_{[0,1]}\frac{(1-\lambda)^2+\lambda E(1)}
                       {(1-\lambda)^2+\lambda E(q)}\dd\mu(\lambda),
 \qquad 0<q\le\pi .
\end{equation}
For later use the integrand has been extended continuously to $\lambda=1$. Reweight $\mu$ by this ratio of kernels at $q=1/R$ and normalize to a probability $\nu_q$. Write
\[
 u=\frac{(1-\lambda)^2}{(1-\lambda)^2+\lambda E(q)},\qquad h=q\cot(q/2).
\]
Differentiation away from zero and division of the two kernels give
\begin{align}
 s_\beta(R)&=2-h+h\,\E_{\nu_q}u\as q^2+\E_{\nu_q}u,\label{stiels}\\
 \frac{f(tq)}{f(q)}
 &=\E_{\nu_q}\frac1{u+(1-u)E(tq)/E(q)}\qquad(0<tq\le\pi).\label{stielt}
\end{align}
For $k=E(q/2)/E(q)=1/(4\cos^2(q/4))$ we obtain
\begin{equation}\label{doublingslope}
 1-\frac{a_\beta(2R)}{a_\beta(R)}
 =\E_{\nu_q}\frac{(4k-1)+4(1-k)u}{4(k+(1-k)u)}
 \as s_\beta(R).
\end{equation}
In these comparisons $0<q\le1$. In particular the term $2-h$ is of order $q^2$ and disappears at large scales.

If $R\to\infty$ and $s_\beta(R)\to0$ along a sequence of possibly varying temperatures, then for every fixed $t>0$
\begin{equation}\label{flatfreq}
 f(t/R)/f(1/R)\longrightarrow t^{-2}.
\end{equation}
Indeed $\E_{\nu_q}u\to0$, and on compact subintervals of $0<t<\infty$ the denominator in \eqref{stielt} is bounded away from zero for small $q$. The same conclusion holds if $D_\beta(R)\to0$. To see this, use
\[
 T_\beta(R)\ge\tfrac12\big(a_\beta(R/2)^2+a_\beta(R)^2\big).
\]
Then $a_\beta(R)/a_\beta(R/2)\to1$, so \eqref{doublingslope} applies at $R/2$. Taking the ratio of \eqref{flatfreq} at parameters $t/2$ and $1/2$ for that radius proves the claim.
% --- end spectral ---
% --- currents ---
\section{A four-current inequality on a finite graph}\label{currents}

Here the graph is finite and loopless, with arbitrary finite couplings $K_e\ge0$ at zero field. Parallel edges are allowed. We derive the two-observation inequality of \cite[Propositions 3.1 and 3.2]{H}. Only its diagonal specialization is needed for Theorem~\ref{power}. The exact correction to the two-visit bound will be useful in Section~\ref{noise}.

\subsection{Binary switching and component deletion}\label{binary}

A current $n$ has multiplicities $n_e\in\{0,1,\ldots\}$, weight $\prod_e K_e^{n_e}/n_e!$, and sources $\partial n$ given by the vertices of odd degree. Let $Z(A)$ be the sum of weights with source set $A$, and put $Z=Z(\varnothing)$. With the uniform probability on spin configurations as reference measure, expansion of the exponential gives $G(A)=\av{\prod_{x\in A}S_x}=Z(A)/Z$. Lists of labels in source sets are always reduced modulo two, so $aa=\varnothing$. Component statements retain the original labelled vertices.

In a product of $k$ such expansions, label the copies of each edge of the total multigraph $M$ and colour them by their current. The common normalized weight of each allocation is
\begin{equation}\label{allocation}
 c_M^{(k)}=Z^{-k}\prod_e K_e^{M_e}/M_e! .
\end{equation}
The multinomial count supplies the individual factorials. In particular, for two colours the possible first-colour boundaries are precisely the sets of even cardinality in every component of $M$. The other boundary is then determined. The parity constraints are the incidence equations over $\F_2$. A forest solves any feasible constraint, and adding the kernel gives the same number of allocations for every feasible choice.

This proves the switching rule at fixed total \cite{RC,AD}. In particular $G(A\triangle B)\ge G(A)G(B)$ by comparison of the splits $(A\triangle B,\varnothing)$ and $(A,B)$. Taking $B$ to be a bond's endpoints gives nonnegativity of $\partial_{K_e}G(A)$.

Write $\PP^{ab,0}$ for two independent currents with sources $ab,\varnothing$, and $C_{ab}$ for the component of $a$ in the union of their positive edges. It contains $b$ by parity. A singleton is included if $a=b$ is isolated. Terms of zero total weight are read in their unnormalized form. Switching gives
\begin{align}
 G(a,b)\PP^{ab,0}(i\in C_{ab})&=G(a,i)G(i,b),\label{visit}\\
 J(a,b,i,l)&=G(a,b)G(i,l)
     \PP^{ab,il}(\text{all four labels connected}).\label{meet}
\end{align}
For the first identity the alternative split is $ai,ib$. For the second, the labels in the total are either all in one component or split into two pairs. In the former case all three pairings are feasible. In the latter only the actual component pairing is feasible. The split with all sources in the first current is always feasible. This proves \eqref{meet} by \eqref{Jdef}, also when labels coincide. Thus
\begin{equation}\label{Jpos}
 0\le J(a,b,i,l)\le \min_{rs\mid tu} G(r,s)G(t,u),
 \qquad J(a,z,z,b)=G(a,z)G(z,b),
\end{equation}
where the pairing uses the four supplied labels. Likewise, for any even list of sites,
\begin{equation}\label{wick}
 \av{S_{x_1}\cdots S_{x_{2k}}}
 \le \sum_{\text{pairings }\pi}\prod_{ij\in\pi} G(x_i,x_j).
\end{equation}
Indeed, in the all-sources plus vacuum split, the first label shares a component with at least one other label. Use a union bound over possible partners, switch off the pair, then iterate. Repetitions also follow by cancelling two equal spins and retaining their pairing.

For a realization of $C=C_{ab}$ let $H$ be the induced complement and $B=G_H$ its pair matrix, extended by zero whenever a site has been deleted, even on the diagonal. Let $D=G-B$ entrywise. On exposing $C$ the two exterior currents are independent vacuum currents, since all edges leaving $C$ are vacant. Replacing one exterior partition by a partition with sources $il$ counts exactly the configurations in the $ab,il$ split whose marked pairs are disconnected. It follows that
\begin{align}
 G(a,b)\E^{ab,0}D(i,l)&=J(a,b,i,l),\label{loss}\\
 G(a,b)\PP^{ab,0}(i,l\in C)
 &=G(i,l)\big[G(a,i)G(b,l)+G(a,l)G(b,i)\big]\notag\\
 &\hspace{9mm}-G(a,b)\E^{ab,0}D(i,l)^2.\label{visit2}
\end{align}
For the second line, the weight of $i\leftrightarrow l$ in the $ab,0$ split is $G(abil)G(i,l)$ by switching. The weight of this connection outside $C$ is $G(a,b)\E^{ab,0}B(i,l)^2$, since a vacuum pair connects two sites with probability equal to the square of their pair correlation. Subtract and use \eqref{loss}. These identities agree with the visit estimates of \cite[Appendix A]{AD} and the deletion identities of \cite[Section 2]{H}.

\subsection{Positivity with four colours}\label{colourproof}

Fix a labelled total $M$ with four distinct odd marks $x_1,\ldots,x_4$. Count four-colour allocations as follows.
\begin{itemize}
\item $L$ counts those with all sources in colour one.
\item $R_\pi$ counts those with the two pairs of the pairing $\pi$ in colours one and two, in a specified order. Colours three and four are sourceless.
\item $T$ counts the subset of the latter allocations in which a single component of colours one and two contains all four marks.
\end{itemize}
After fixing the two vacuum colours, binary switching shows that $T$ is independent of $\pi$ and
\begin{equation}\label{LR}
 L=R_{12|34}+R_{13|24}+R_{14|23}-2T .
\end{equation}
The key inequality from \cite[Proposition 3.1]{H} is
\begin{equation}\label{sign}
 L^2\le \sum_\pi R_\pi^2 .
\end{equation}
We give the local sign calculation to specify exactly which conditioning the proof allows.

Index the four colours by $p\in\F_2^2$, and use $q(p)=p_1p_2$, $Ip=(p_2,p_1)$. At each vertex take eight independent uniform signs $s_p,t_p$, independently across vertices. Put
\[
 O_{ip}=\tfrac12(-1)^{q(i)+i\cdot p},\qquad
 \phi_{h,i}=\sum_p O_{ip}s_p t_{p+h},\qquad h,i\in\F_2^2 .
\]
All mixed monomials in these sixteen real variables have nonnegative expectations. To prove this, write the sign exponents of $s_p,t_p$ as
$\alpha q(p)+u\cdot p+c$ and $\beta' q(p)+v\cdot p+d$, respectively. All eight bits of the coefficients are independent uniform bits since every Boolean table on two bits has this unique polynomial form. Put $w=u+v$. Using $q(p+h)=q(p)+q(h)+p\cdot Ih$ and
$\sum_p(-1)^{q(p)+z\cdot p}=2(-1)^{q(z)}$ gives
\begin{equation}\label{signformula}
 \phi_{h,i}=
 \begin{cases}
 2\ind_{\{i=w+\beta'Ih\}}\,(-1)^{(v+\beta'w)\cdot h+c+d+q(w)}
        &\alpha=\beta',\\
 (-1)^{(Iw)\cdot i+(v+\beta'w)\cdot h+c+d+q(w)+\beta' i\cdot h}
        &\alpha\ne\beta'.
 \end{cases}
\end{equation}
In the first case fix $\beta',w$. A monomial either vanishes or has an overall sign which is a character of the uniform coefficients $v+\beta'w,c+d+q(w)$. In the second case condition only on $\alpha\ne\beta'$. The four coefficients $Iw,v+\beta'w,c+d+q(w),\beta'$ are jointly uniform. Here one must average over $\beta'$ as well. In both cases the sign average of every nonvanishing monomial is zero or one.

Take a product of scalar products of the $\phi$ vectors at the ends of every labelled edge, multiplied by one insertion $\phi_{0,i}$ at each mark, using all four $i$ once. Expand over the edges and take expectations independently at the vertices. The result is nonnegative by the preceding paragraph. Alternatively, the orthogonality of $O$ makes the scalar product on each edge factor as
\[
 \sum_{h,i}\phi_{h,i}(x)\phi_{h,i}(y)
 =\left(\sum_p s_p(x)s_p(y)\right)\left(\sum_r t_r(x)t_r(y)\right).
\]
The insertions force the same colour in the two copies at each mark. For fixed insertion colours $(p_i)$, averaging the signs imposes the boundary constraints in both copies, giving the square of the allocation count on the \emph{same} $M$. Every insertion colour must occur an even number of times. The coefficient of the equal-colour case is $\sum_p\prod_i O_{ip}=-1/4$. For each pairing with two distinct colours the coefficient is $1/4$, since removing the distinctness restriction gives zero by row orthogonality. The expectation is therefore $(\sum_\pi R_\pi^2-L^2)/4$, proving \eqref{sign}.

Writing $d_\pi=R_\pi-T\ge0$, equations \eqref{LR} and \eqref{sign} give
$\sum_{\pi<\rho}d_\pi d_\rho\le T^2$. For any two distinct pairings,
\begin{equation}\label{colour}
 R_\pi R_\rho\le T(R_\pi+R_\rho).
\end{equation}

\subsection{Two observation sites}

For nonnegative finite spin sums $A_i$ (nonnegative coefficients) put
\[
 p_i(u)=G(A_i,u),\qquad
 H_{ij}(u,w)=p_i(u)p_j(w)+p_i(w)p_j(u).
\]
For a nonnegative finitely supported kernel $b(u,v)$, put
\begin{equation}\label{energy}
 \calE(b)=\sum_{ij|kl\in\{12|34,13|24\}}
 \sum_{u,v,w,z} b(u,v)b(w,z)G(u,w)G(v,z)H_{ij}(u,w)H_{kl}(v,z).
\end{equation}
The order of the pairs in the displayed set matters. No symmetry of $b$ is assumed.

\begin{prop}[Four-current inequality, {\cite[Proposition 3.2]{H}}]\label{transportprop}
With the notation above,
\begin{equation}\label{transport}
 \left(\sum_{u,v} b(u,v)p_1(u)p_4(v)J(A_2,u,A_3,v)\right)^2
 \le J(A_1,A_2,A_3,A_4)\calE(b).
\end{equation}
\end{prop}
\begin{proof}
First use four distinct sites $x_i$ as arguments and take the two observations off the marks. On a fixed total $M$, count assignments with the four boundary lists $x_1u,x_2u,x_3v,x_4v$, subject to $u\leftrightarrow v$ in colours two and three together. Switching the connection exchanges the roots in colours two and three. Choose the path as a function of their total alone, so the switch is reversible. If $u=v$, take the empty path.

Let $S_M$ be the constrained count summed against $b(u,v)$. Drop the connection condition before or after the switch. In either case group the colours by common root. Given the two group totals, binary switching within each group replaces two sources to a root by a pair and a vacuum whose union visits the root. After a deterministic relabelling of colours, $S_M$ is at most each of the sums, over the two indicated $R_\pi$, of
\[
 Z_b=\sum_{u\in C_1,\,v\in C_2} b(u,v).
\]
Here each pair colour is grouped with a different vacuum colour, and $C_1$ is the component of the group containing $x_1$. The other marked component is $C_2$.

For $\pi=12|34,13|24$, Cauchy--Schwarz gives
$S_M^2/R_\pi\le\sum_{\text{allocations in }R_\pi}Z_b^2$ when $R_\pi>0$. Add the two bounds and use \eqref{colour}. Thus
\[
 S_M^2\le T\sum_{\pi\in\{12|34,13|24\}}\ \sum_{\text{allocations in }R_\pi}Z_b^2 .
\]
If either count vanishes, $S_M=0$, which includes the case $T=0$ by \eqref{colour}.

Take square roots, sum over $M$ with weights \eqref{allocation} for $k=4$, and apply Cauchy--Schwarz. By \eqref{meet} the sum of the weighted $T$ equals $J(x_1,x_2,x_3,x_4)$. The weighted sum of $S_M$ is the expression on the left of \eqref{transport} before squaring, using \eqref{meet} in colours two and three. Only after summing over totals do the two groups in the second moments factor. Apply \eqref{visit2} to both, dropping the subtracted squares, to obtain \eqref{energy}.

For coincidences attach four distinct leaf vertices by positive bonds to the original marks. Integrating out the leaves leaves the old law unchanged. In the inequality each leaf supplies its bond hyperbolic tangent twice on both sides. Cancel those factors. For nonnegative endpoint sums take the square root of the site inequality, sum with the product of the four coefficient weights, and use Cauchy--Schwarz. Both $J$ and $\calE$ are multilinear in those four slots. This proves the proposition.
\end{proof}

For $b(u,v)=\ind_{\{u=v\in Q\}}$, the identity with a repeated argument in \eqref{Jpos} reduces \eqref{transport} to
\begin{equation}\label{diagonal}
 \left(\sum_{u\in Q}\prod_{i=1}^4 p_i(u)\right)^2
 \le J(A_1,A_2,A_3,A_4)
   \sum_{u,w\in Q} G(u,w)^2
     \sum_{ij|kl\in\{12|34,13|24\}} H_{ij}(u,w)H_{kl}(u,w).
\end{equation}
Only spin correlations occur in \eqref{transport} and \eqref{diagonal}. Free exhaustion at any fixed finite set of marks and observations therefore gives both inequalities in infinite volume. No nonlocal connectivity event is passed through a weak limit.
% --- end currents ---
% --- strict ---
\section{A strict power from an averaged spectral derivative}\label{strict}

We isolate the two directions in which a small derivative leads to a contradiction. It fixes a limiting two-point function, which places a restriction on fourth cumulants. It also bounds the bubble on exactly the same scales, giving a fourth cumulant incompatible with that restriction.

\subsection{A Coulomb limit from one axis}\label{coul}
Consider a sequence $R\to\infty$ with subcritical temperatures allowed to vary. Suppose \eqref{flatfreq} holds and $M=f(1/R)\to\infty$. We will also use this argument for critical spectra after Section~\ref{criticaldensity}. Define
\[
 W_R(p)=F(p/R)/M,\qquad H_R(p)=1/W_R(p)
\]
on the expanding central period. For fixed $p\ne0$, \eqref{sand} and \eqref{flatfreq} give
\begin{equation}\label{rough}
 |p|^2\le\liminf H_R(p)\le\limsup H_R(p)\le\norm p_1^2.
\end{equation}
In particular $H_R(te_i)\to t^2$. Also $H_R(0)\to0$ by comparison with $H_R(te_1)$ as $t\downarrow0$.

\begin{lem}\label{rigid}
Under these assumptions,
\begin{align}
 W_R(p)&\longrightarrow\norm p_2^{-2}\qquad(p\ne0),\label{Wlimit}\\
 \mu_R:=\frac1M\sum_{x\in\Z^3}G(x)\delta_{x/R}
 &\longrightarrow\frac{\dd^3x}{4\pi\norm x_2}\label{mulimit}
\end{align}
in the space of tempered distributions, and vaguely as locally finite measures in \eqref{mulimit}.
\end{lem}
\begin{proof}
Let $n$ be a signed coordinate unit vector or a unit vector in a face diagonal direction. For $b\perp n$ and fixed $0\le u<v$ we claim
\begin{equation}\label{excess}
 \liminf_{R\to\infty}\big[H_R(b+vn)-H_R(b+un)\big]\ge v^2-u^2 .
\end{equation}
First take a coordinate direction. For $K_R(t)=H_R(b+tn)$ and $z_R(t)=E(t/R)$, reciprocal concavity gives, for fixed $T>v$ and sufficiently large $R$,
\[
 K_R(v)-K_R(u)\ge
 \frac{z_R(v)-z_R(u)}{z_R(T)-z_R(u)}
 \big[K_R(T)-K_R(u)\big].
\]
Take $R\to\infty$ first. The ratio tends to $(v^2-u^2)/(T^2-u^2)$, the endpoint at $T$ has lower limit at least $T^2$ by \eqref{rough}, and $K_R(u)$ has a bounded upper limit independent of $T$. Now let $T\to\infty$. This proves \eqref{excess} along coordinate axes. Increasing the coordinates in succession, starting at zero, gives $\liminf H_R(p)\ge\norm p_2^2$.

For a diagonal direction use $F^\sharp$ in place of $F$ and $z_R(t)=E(\sqrt2\,t/R)$. At any fixed frequency the shifted term in \eqref{alias} is bounded by \eqref{high}, hence is $o(M)$. By \eqref{rough} the change to the normalized reciprocal tends to zero. The improved Euclidean lower bound at $b+Tn$ is at least $T^2$, so the same chord argument proves \eqref{excess}.

Let $D_R^*(p)=H_R(p)-\norm p_2^2$. Each permitted move in \eqref{excess} has a nonnegative lower limit for the \emph{difference} of $D_R^*$ at the two endpoints. Replace two nonzero coordinate slots by the rotated pair $(p_i+p_j,p_i-p_j)/\sqrt2$. Increase the smaller absolute value to the larger, maintaining its sign or choosing either sign if zero. This is one permitted move. In the original coordinates it eliminates one nonzero entry. At most two moves reach an axis, on which $D_R^*\to0$. Adding the inequalities for differences proves $\limsup D_R^*(p)\le0$. This proves \eqref{Wlimit}.

The Fourier transform of $\mu_R$ is the periodic continuation of $W_R$. In the central period \eqref{envelope} bounds it by $\max(1,|p|^{-2})$. For a Schwartz test, each translated period with translation $2\pi R j$, $j\in\Z^3\setminus\{0\}$, contributes at most $C_m R^{3-m}|j|^{-m}$ for any $m>3$. Dominated convergence and the Newtonian kernel identity
$\mathcal F[(4\pi\norm{x}_2)^{-1}](p)=\norm{p}_2^{-2}$ prove \eqref{mulimit}. Positivity gives bounded mass on every compact set by testing against a smooth majorant. Smooth approximation then gives vague convergence.
\end{proof}

Set $w=M/R^3$. For each fixed $K\ge1$ and $h>0$ we eventually have
\begin{align}
 G(x)&\ge c_K w &&(|x|\le KR),\label{localfloor}\\
 G(x)&\le C_h w\,R/|x| &&(|x|\ge hR).\label{far}
\end{align}
To see the first, test \eqref{mulimit} against a nonzero nonnegative smooth function supported in $4K<|y|<5K$. The sum of the test weights is $O_K(R^3)$ and the integral in the limit is positive. By \eqref{mms} each pair with $|x|\le KR$ dominates every pair in the test annulus. For \eqref{far} use \eqref{mms}, $X_R\as M$ and \eqref{slide}, with monotonicity of $X$ for $hR\le |x|\le R$.

\subsection{Three fixed spins and one moving spin}\label{line}

The next lemma states the obstruction we need. It is a statement about a single line of three fixed insertions. We do not assume that an uncountable family of point fields, or even the full four-point function, has a continuum limit.

\begin{lem}[An obstruction on a line]\label{linelemma}
Suppose \eqref{mulimit} and \eqref{far} hold, with the zero-field pairing bounds and coordinate reflection positivity. With $m=\lfloor R\rfloor$, $Y_1=0$, $Y_2=me_1$, $Y_3=2me_1$, define
\begin{equation}\label{hdef}
 H_R^{(4)}(x)=w^{-2}J(\lfloor Rx\rfloor,Y_1,Y_2,Y_3).
\end{equation}
For every nonnegative smooth compactly supported $\psi$ on $\R^3$,
\[
 \int_{\R^3}\psi(x) H_R^{(4)}(x)\dd^3x\longrightarrow0 .
\]
In particular $H_R^{(4)}$ cannot be bounded below by a fixed positive number on a fixed ball.
\end{lem}
\begin{proof}
Pair the moving point with its farthest fixed point. The distance is at least a constant times $R(1+|x|)$, and the other two points are separated by at least $m$. Equations \eqref{Jpos} and \eqref{far} imply the uniform bound
\begin{equation}\label{hbound}
 0\le H_R^{(4)}(x)\le C/(1+|x|).
\end{equation}
This includes the cells at the three fixed spins. At a coincidence the repeated-label formula in \eqref{Jpos} gives a product of two well-separated correlations.

\paragraph{A null test.}
First take a real smooth test $\varphi$ with compact support in $x_2>b>0$, and put $f=-\Delta\varphi$. Reflect about the lattice layer nearest $Rb$ in that coordinate, writing $\theta_R$ for the reflection and $\theta$ for its continuum limit at $b$. Put
\[
 \psi_v^*=w^{-1/2}S_v,\qquad
 L_R(f)=R^{-3}\sum_v f(v/R)\psi_v^* .
\]
Grouping the two lattice sums by displacement after reflection gives the exact equality
\[
 \av{L_R(f)\,\theta_R L_R(f)}
 =\int \left[R^{-3}\sum_z f(z/R)f\big((\theta_R z)/R+t\big)\right]\dd\mu_R(t).
\]
The bracket converges uniformly, with error $O(R^{-1})$ on a common compact support, to $\int f(y)f(\theta y+t)\dd^3y$. This estimate includes the rounding of the plane. By \eqref{mulimit} the reflected squared norm tends to
\begin{equation}\label{null}
 \iint \frac{f(x)f(y)}{4\pi\norm{x-\theta y}_2}\dd^3x\dd^3y=0 .
\end{equation}
Indeed the reflected supports are separated. Integration by parts against $\varphi(x)$ gives zero since the Newtonian kernel is harmonic there.

For $V$ equal to the product of the three $\psi_{Y_j}^*$ or to any one of them, the reflected observable $\theta_R V$ is on the same side as the test. Its squared reflection norm $\av{V\theta_R V}$ is bounded. For the product, the six sites are separated by at least $c_bR$ and the fifteen terms of \eqref{wick} are each $O_b(w^3)$ before normalization. The single-site case uses the same separation. Cauchy--Schwarz in \eqref{rp} and \eqref{null} give $\av{L_R(f)V}\to0$. This applies both to the four-spin term and to the three subtracted pairings, since $\av{\psi_{Y_i}^*\psi_{Y_j}^*}$ is bounded for $i\ne j$.

In the combined expression for $J$, replacing the average of $f$ on each mesh cell by its value at the lower corner costs $O(R^{-1})$ by \eqref{hbound}. Consequently
\begin{equation}\label{harmonic}
 \int H_R^{(4)}(-\Delta\varphi)\dd^3x\longrightarrow0
 \qquad\big(\varphi\in C_c^\infty(\R^3\setminus\R e_1)\big).
\end{equation}
To obtain all such tests use both signs in coordinates two and three, and a finite smooth partition of unity on the compact support. Apply the Laplacian to the pieces \emph{after} partitioning $\varphi$.

\paragraph{Removing the line.}
Let
\[
 U(x)=(1+\norm x_2^2)^{-1/2},\qquad
 -\Delta U=3(1+\norm x_2^2)^{-5/2}>0 .
\]
Take a smooth cutoff $\chi_L$ equal to one in the ball of Euclidean radius $L$ and zero outside radius $2L$, obtained by dilation. For $\rho=(x_2^2+x_3^2)^{1/2}$ put $\zeta_\epsilon(x)=\zeta(\log\rho/\log\epsilon)$, extended by one at $\rho=0$. Here $0<\epsilon<1/2$ and $\zeta$ is smooth, zero below one and one above two. Both cutoffs take values between zero and one. In the ball of radius $2L$,
\[
 \norm{\nabla\zeta_\epsilon}_1\le C_L\epsilon/|\log\epsilon|,\qquad
 \norm{\Delta\zeta_\epsilon}_1\le C_L/|\log\epsilon| .
\]
For the second bound use $\Delta\log\rho=0$ on $\epsilon^2<\rho<\epsilon$ and integrate $C\rho^{-2}/|\log\epsilon|^2$ in the two transverse variables. There is no distributional contribution at the line since the cutoff is constant near it.

Use $\varphi=(1-\zeta_\epsilon)\chi_L U$ in \eqref{harmonic}. Terms differentiating $\zeta_\epsilon$ cost $O_L(1/|\log\epsilon|)$ uniformly in $R$. On the outer transition annulus the terms differentiating $\chi_L$ but not $\zeta_\epsilon$ cost $O(1/L)$ after integration, by \eqref{hbound}, $U=O(1/L)$ and $|\nabla U|=O(1/L^2)$. It follows that
\[
 \limsup_R\int H_R^{(4)}(1-\zeta_\epsilon)\chi_L(-\Delta U)\dd^3x
 \le C/L+C_L/|\log\epsilon|.
\]
For a fixed compact set inside the ball of radius $L$, the omitted tube contributes $O_L(\epsilon^2)$ by \eqref{hbound}. First let $\epsilon\downarrow0$, then $L\to\infty$. Since $-\Delta U$ has a positive minimum on the compact set and $H_R^{(4)}\ge0$, its mass there tends to zero.
\end{proof}

\subsection{Closing the short proof}\label{closure}

\begin{prop}\label{avgap}
There are $\kappa>0$ and $R_0<\infty$ such that $D_\beta(R)\ge\kappa$ whenever $0\le\beta<\crit$ and $R\ge R_0$.
\end{prop}
\begin{proof}
Otherwise take $R\to\infty$ and subcritical $\beta$ with $D_\beta(R)\to0$. We have \eqref{flatfreq}, and $a_\beta(R)^2\sim T_\beta(R)\ge c/R$ since $a_\beta(1)\ge c'>0$. Thus $M=R^2a_\beta(R)\to\infty$. Lemma~\ref{rigid} applies. Also for every fixed $K\ge1$, by the decrease of $T_\beta$ and \eqref{bubble},
\begin{equation}\label{smallbubble}
 B_{\beta,KR}\le C_K R T_\beta(R)\le C'_K R a_\beta(R)^2=C'_K R^3 w^2.
\end{equation}
This estimate uses the very sequence on which the two-point limit has been identified.

Take any four marks in $\Lambda_{KR}$ and a cube $Q$ of side comparable to $R$ at distance comparable to $R$ from all four. The constants may depend on $K$. By \eqref{localfloor} and \eqref{far} all four pair functions on $Q$ are comparable to $w$. The left side of \eqref{diagonal} is at least $c_K R^6w^8$. Its right side is bounded above by
\[
 C_K J(x_1,x_2,x_3,x_4) R^3 w^4 B_{\beta,2R}
 \le C'_K J(x_1,x_2,x_3,x_4)R^6 w^6,
\]
choosing the diameter of $Q$ at most $2R$. Hence $J\ge c_K w^2$ uniformly for those marks. Use the three fixed points in \eqref{hdef} and a fourth point on the cells of a small ball about $e_2$, with $K=4$. This violates Lemma~\ref{linelemma}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{power}]
Reduce $\kappa$ if necessary so that $0<\kappa<1$. Integrating \eqref{avgD} gives $T_\beta(R)/T_\beta(r)\le C(R/r)^{-\kappa}$, absorbing $r<R_0$ by monotonicity. Use \eqref{bubble} to obtain \eqref{powerB}. The bound $X_{\beta,R}^2\le|\Lambda_R| B_{\beta,R}$ and \eqref{mms} give \eqref{powerG}. All of these are finite sums or finite lists of correlations at fixed $r,R$. Passing to $\beta\uparrow\crit$ proves the critical statement. Taking logarithms on the axis proves the assertion about $\eta$.
\end{proof}

\begin{rem}[An alternative scale choice]\label{maximizer}
For \eqref{powerG} alone, one can select scales without differentiating. If there is no uniform strict power for $X_{\beta,r}$ below criticality, \eqref{fx} gives for every large integer $n$ a $\beta_n<\crit$ such that $\sup_{r\ge1}r^{1/n}a_{\beta_n}(r)\ge n$. The supremum is attained at some $L$ by subcritical summability. As $a_{\beta_n}\le C$, $L\ge(n/C)^n$. Put $R=L/n$. For $1\le r\le L$,
\[
 a_{\beta_n}(L)\le a_{\beta_n}(r)\le (L/r)^{1/n}a_{\beta_n}(L).
\]
This gives \eqref{flatfreq}, $R^2a_{\beta_n}(R)\to\infty$ and, by integration, \eqref{smallbubble}. The same contradiction follows.
\end{rem}
% --- end strict ---
% --- planes ---
\section{Prediction from a plane and critical growth}\label{planes}

We turn to Theorems~\ref{ng} and~\ref{slope}. This section does not use Theorem~\ref{power}. We need a lower bound on relative growth of $X_R$ that is strictly faster than linear. The argument starts from the plane observation of \cite[Lemma 4]{NN}. We give a frequency decomposition to make the constants uniform in the distance to the plane.

\subsection{The critical density}\label{criticaldensity}

At $\crit$ the free susceptibility is infinite. For example the sharp length of \cite[Definition 1.1]{DP} is infinite at $\crit$. Applied to a cube this says that $\crit$ times the sum of the finite-volume correlations from its centre to the inner endpoints of the outgoing edges, counted with multiplicity, is at least $1/2$. The infinite-volume correlations dominate them. Summing over the disjoint boundaries proves divergence. See also \cite[Corollary 5.8]{AD}.

We first justify that the critical density used on a specific ray in \eqref{slopedef} has an unambiguous continuous representative off zero. On $\T^3\setminus\{0\}$ the subcritical transform satisfies
\begin{equation}\label{smooth}
 |\partial_{q_i}F_\beta(q)|\le C F_\beta(q)/|q|.
\end{equation}
Indeed, the logarithmic derivative of each kernel \eqref{kernel} is at most $C/\dist(t,2\pi\Z)$ in absolute value. Use this directly if $|q_i|\ge |q|/2$. Otherwise choose $j$ with $|q_j|=|q|$. Both $q_i+q_j$ and $q_i-q_j$ are at distance at least $|q|/2$ from $2\pi\Z$. Apply the two diagonal estimates to the two partial derivatives of $F_\beta^\sharp$ in those variables and add. In the shifted term the $i$th coordinate is at least $\pi/2$ away from zero modulo $2\pi$. Both the shifted term and its $i$th derivative are uniformly bounded by \eqref{high} and the coordinate estimate. Subtract this derivative and use $F_\beta\ge c_0$.

Thus $F_\beta$ is precompact locally uniformly off zero. The bound $C|q|^{-2}$ from \eqref{envelope} is integrable, so along every converging subsequence convergence also holds in $L^1$. All limiting Fourier coefficients are $\Gc(x)$, which identifies a single continuous representative $\Fc$ off zero. There is no additional singular measure. Equations \eqref{mms}--\eqref{envelope} pass to criticality. The reciprocal concavity inequalities pass too, setting $1/\Fc(0)=0$ by susceptibility divergence and \eqref{fx}. The probabilities in \eqref{normalized} have a subsequential limit on $[0,1]$. Since the kernel ratios are continuous there for every $q>0$, this gives \eqref{normalized} for $f(q)=\Fc(qe_1)$ without using a finite unnormalized measure at zero transverse frequency. Its derivatives on compact subintervals away from zero follow by differentiating the bounded kernels. This proves \eqref{stiels}--\eqref{flatfreq} for $a,s$ of \eqref{slopedef}.

\subsection{An exact prediction inequality}\label{planelemma}
In a finite graph let $P$ be a set of vertices. Write $\calP_P^G$ for the quadratic form
\begin{equation}\label{exactvar}
 \calP_P^G(f,f)=\min_{\supp b\subset P} G(f-b,f-b)
\end{equation}
and for its polarization. We call this exact observation because the predictor can use each spin in $P$ without measurement noise. The predictor is linear.

\begin{lem}\label{decreases}
Increasing any bond $uv$ incident to $P$ decreases $\calP_P^G$ in quadratic form order.
\end{lem}
\begin{proof}
Suppose $u\in P$. The finite-volume covariance is strictly positive definite because the measure has full support. The optimal coefficients are smooth in the couplings, and the residual $W=S(f-b)$ is orthogonal to every observed spin. In the derivative of the minimum, the derivatives of the coefficients therefore contribute zero. For the remaining derivative one has
\begin{equation}\label{prediction}
 \partial_{K_{uv}}\calP_P^G(f,f)
 =2\av{S_u W}\av{S_v W}-2J(u,v,W,W)\le0 .
\end{equation}
The product is zero. For the last term hold the residual fixed and tilt the law by $\exp(tW)$. The second derivative of $\Cov_t(S_u,S_v)$ at zero is $-2J(u,v,W,W)$. By Ding, Song and Sun \cite[Corollary 1.3]{DSS}, the covariance for \emph{any real field} is at most its zero-field value. Thus zero is a maximum. We use no monotonicity along the signed ray of fields.
\end{proof}

For $\beta<\crit$ take $P=\{x_1=0\}$ and write
\[
 K_m(p)=\sum_{y\in\Z^2}G_\beta(m,y)e^{-ip\cdot y},\qquad p\in\T^2,\quad m\ge0 .
\]
By the moment argument of Section~\ref{mixture},
\begin{equation}\label{Km}
 0\le K_m\le K_0,\qquad (2m+1)K_m(p)\le F_\beta(0,p).
\end{equation}
We claim, with $b(m)=G_\beta(me_1)$, that
\begin{equation}\label{predict}
 b(2m)\le 2\int_{\T^2} \frac{K_m(p)^2}{K_0(p)}\dd_*p,\qquad m\ge1.
\end{equation}

Take symmetric free boxes. Remove the bonds from layer $-1$ to layer $0$. For $S_{-me_1}+S_{me_1}$ the zero predictor now has cost two by disconnection. Restore the bonds. By Lemma~\ref{decreases} the optimal residual variance is at most two. The original variance in the restored graph is $2+2G(-me_1,me_1)$, so the squared norm of the projection is at least $2G(-me_1,me_1)$.

To pass to infinite volume, extend each finite plane covariance by the identity on the missing sites of $\ell^2(P)$. These operators have a uniform lower bound by parity conditioning. Their norms are bounded at fixed $\beta<\crit$ by summable domination of their rows. The columns converge in $\ell^2$ by the same domination, hence the operators converge strongly by density of finite vectors. Their inverses converge strongly by the resolvent identity and the uniform positive lower bound. The cross-covariance vector with any fixed finite spin sum converges in $\ell^2$ as well. In the present case its transverse transform is $2K_m$, and the plane covariance has symbol $K_0$. The squared projection norm is therefore $4\int K_m^2/K_0$, proving \eqref{predict}. Later we will use the same exhaustion argument for arbitrary fixed finite sums.

\subsection{Uniform summability over earlier scales}\label{earlier}
For dyadic $s$ set
\[
 L_s=X_{\beta,s}/s,\quad
 P_s=\sum_{\substack{D=1,2,4,\ldots\\D\le s}}L_D,\qquad Q_s=P_s/L_s.
\]
Here $P_s$ is a scalar sum. First work at $\beta<\crit$. For dyadic $r$, integrating $F_\beta(t,p)$ over the disjoint bands $1/(2D)<t\le1/D$ with $D\le r$ gives
\[
 K_0(p)\ge cP_r\quad (|p|\le1/r).
\]
This uses \eqref{fx} and monotonicity of the truncated susceptibility in the radius. For $0<|p|\le1$, integration from $0$ to $|p|$ gives $K_0(p)\ge c|p| F_\beta(0,p)$. The estimate extends with a changed constant to the remaining transverse frequencies by \eqref{high} and the covariance lower bound. In particular $K_s/K_0\le C/(s|p|)$ by \eqref{Km}.

For $0<\epsilon\le1$ we need
\begin{equation}\label{freqsmall}
 \int_{|p|\le\epsilon/s} K_s(p)\dd_*p\le C\epsilon X_{\beta,s}/s^3 .
\end{equation}
Set $t=s/\epsilon$ and let $\nu$ be the uniform probability on the transverse square of radius $\lfloor t/8\rfloor$. Its transform has modulus at least $1/2$ on this integration region. Since $K_s\ge0$, the left side is at most
\[
 4\int|\widehat\nu|^2 K_s\dd_*p
 \le Ct^{-2}\sum_{|y|\le t}G_\beta(s,y).
\]
By \eqref{mms} and \eqref{slide} each summand is at most $C X_{\beta,s}/[s^2(s+|y|)]$. Summing in two transverse dimensions proves \eqref{freqsmall}.

For $1\le r\le s$ dyadic, split the integral in \eqref{predict} into three regions. On $|p|\le\epsilon/s$ use \eqref{freqsmall} and $K_s/K_0\le1$. On $\epsilon/s\le |p|\le 1/r$ use
\[
 \frac{K_s(p)}{K_0(p)}
 \le \frac{C F_\beta(0,p)}{s P_r}
 \le \frac{C L_s}{\epsilon^2 P_r}
\]
by \eqref{fx} and \eqref{slide}. Outside use $K_s/K_0\le Cr/s$. As $\int K_s\dd_*p=b(s)\le C X_{\beta,s}/s^3$, this proves
\[
 b(2s)\le \frac{C X_{\beta,s}}{s^3}
 \left(\epsilon+\frac{L_s}{\epsilon^2 P_r}+\frac rs\right).
\]
For large $Q_s$ take $r$ the largest dyadic at most $s/\sqrt{Q_s}$, and $\epsilon=Q_s^{-1/3}$. The choice exists since $Q_s\le 2s$. Also $P_s-P_r\le X_{\beta,s}/r\le2\sqrt{Q_s}L_s$, hence $P_r\ge P_s/2$ for large $Q_s$. For bounded $Q_s$ use \eqref{mms}. We obtain
$b(2s)\le C(X_{\beta,s}/s^3)Q_s^{-1/3}$.
For $s\ge2$, $Q_{s/2}\ge(Q_s-1)/2$ follows from $L_{s/2}\le2L_s$. Apply the bound at $s/2$ and use the crude bound for small $Q_s$ to get
\begin{equation}\label{recursion}
 X_{\beta,2s}-X_{\beta,s}\le Cs^3 b(s)
 \le C' X_{\beta,s} Q_s^{-1/3}.
\end{equation}

Pass to $\crit$ at each \emph{fixed} radius in \eqref{recursion}. From now on $L_s,P_s,Q_s$ denote their critical versions. If some $Q_s$ exceeds a sufficiently large fixed threshold, then $X_{2s}\le(3/2)X_s$, whence $Q_{2s}\ge(4/3)Q_s$. Iterating bounds $X_{2^ks}/X_s$ uniformly in $k$ by
\[
 \prod_{j\ge0}\big(1+C'Q_s^{-1/3}(3/4)^{j/3}\big)<\infty ,
\]
contradicting divergence of the susceptibility. Thus $P_s\le C L_s$. Since $P_{s/2}=P_s-L_s\le(1-1/C)P_s$, iteration and rounding give
\begin{equation}\label{growth}
 \sum_{\substack{D\le R\\D\ \mathrm{dyadic}}} X_D/D\le C X_R/R,\qquad
 X_r/X_R\le C(r/R)^{1+\gamma}\quad (1\le r\le R)
\end{equation}
for some $\gamma\in(0,1)$. All dyadic sums start at one.

\subsection{Pointwise comparisons and a lower power}\label{lower}
Let $b(m)=\Gc(me_1)$. Choose fixed $h>0$ small enough that $X_{\lfloor hR\rfloor}\le X_R/2$ for large integers $R$. Put $m=\lfloor hR\rfloor$ and $l=\lfloor m/2\rfloor$. The intervening annulus and \eqref{mms} give $b(m)\gtrsim g_R$, while $b(l)\lesssim_h g_R$. The axial sequence is log-convex by the positive moment representation integrated over the transverse frequencies, followed by a limit at fixed sites. It is strictly positive, for instance by retaining a single path. Extrapolating the secant slope of $\log b$ gives
\[
 b(3R)\ge b(m)\big(b(m)/b(l)\big)^{(3R-m)/(m-l)}\gtrsim_h g_R.
\]
Together with \eqref{mms}, \eqref{slide} and fixed-ratio comparisons this proves
\begin{equation}\label{comp}
 \Gc(x)\as g_{1\vee |x|},\qquad
 \Gc(x)\ge c_K g_R\ (|x|\le KR),\qquad
 \Gc(x)\le Cg_R R/|x|\ (|x|\ge R).
\end{equation}
In particular $\Gc(x)\le C_h g_R$ for $|x|\ge hR$.

For the lower power in \eqref{point}, use \cite[Theorem 1.3, (1.13)]{DP} at $\crit$. The sharp length is infinite there. In dimension three this gives, for sufficiently large $n$,
\[
 1\le C b(n)\left[X_{4n}+n\sum_{j=0}^{4n}(j+2)b(j)\right].
\]
The part $D\le j<2D$ in the sum is at most $C D^2b(D)\le C X_D/D$. Summing by \eqref{growth} and using \eqref{slide} bounds the bracket by $C X_n$, including the $j=0$ term. Thus $1\le C X_n^2/n^3$, so $X_n\gtrsim n^{3/2}$ and $\Gc(x)\gtrsim |x|^{-3/2}$ by \eqref{comp}. The rest of the proof uses \eqref{growth} and \eqref{comp}, and does not require this lower power.
% --- end planes ---
% --- endpoint ---
\section{A small fourth cumulant and a planar cut}\label{endpoint}

We now prove the all-scale bound \eqref{allscale}. The central issue is that the bubble estimate \eqref{smallbubble} was proved only on a particular type of sequence. Here we allow \emph{any} sequence of radii. The component calculations in this section and the next develop the method of \cite[Sections 7--10]{H} for a planar cut. The single plane allows us to compare the cost of an exact linear predictor to that of a noisy predictor supported a positive distance from it.

\subsection{From one quartet to a bulk estimate}\label{bulksection}

Fix $K>0$. Suppose that along a sequence $R\to\infty$ there is a quartet of diameter at most $KR$ with
\begin{equation}\label{bad}
 \alpha_R:=\Jc(x_1,x_2,x_3,x_4)/g_R^2\longrightarrow0 .
\end{equation}
In Sections~\ref{endpoint}--\ref{transfer} we show that such a sequence has a subsequence on which $X_{2R}/X_R\to 4$. The implication will be used at radii with slower growth.

Fix $L\ge1$ and use the notation
\begin{equation}\label{notation}
 N=R^3,\qquad X=X_R,\qquad V=\Lambda_{LR},\qquad Y=\ind_V .
\end{equation}
In particular $X$ always denotes the full \emph{critical} value, even if the graph or its couplings are varied. Dependence on $K,L$ is allowed in constants. We claim
\begin{align}
 \Jc(Y,Y,Y,Y)&\le C\alpha_R^{1/4}N^2 X^2,\label{bulk}\\
 \xi_R:=X^{-3}\max_{i\in V}
 \sum_{l\in V}\Gc(i,l)\Jc(i,l,Y,Y)&=o(1).\label{xi}
\end{align}

Translate the quartet so all its sites are a distance comparable to $R$ from $V$. Put $U=Y/|V|$. In \eqref{transport} take $b=U\otimes U$. For each original row we have $\Gc(x_j,u)\as g_R$ on $V$ by \eqref{comp}. Also $\Gc(U,u)\le Cg_R$ there by a row sum. The energy is bounded by $C g_R^6$ because the four endpoint factors cost $O(g_R^4)$ and the two remaining pair factors average independently to $O(g_R)$ each. The expression inside the square is at least $c g_R^2\Jc(U,x_2,x_3,U)$. Thus the latter cumulant is at most $C\alpha_R^{1/2}g_R^2$. Place $x_2,x_3$ in slots one and four and $U$ in each inner slot. Repeating the argument gives $\Jc(U,U,U,U)\le C\alpha_R^{1/4}g_R^2$, which proves \eqref{bulk}.

For fixed $i$, translate $i,l$ together by each $z\in\Lambda_R$ and enlarge the last two test sets to $\Lambda_{(L+1)R}$. The map $(z,l)\mapsto(i+z,l+z)$ is injective. By nonnegativity and \eqref{bulk} on this larger cube,
\[
 \sup_{i\in V}\sum_{l\in V}\Jc(i,l,Y,Y)\le C\alpha_R^{1/4}NX^2.
\]
On $|i-l|\ge\rho R$ use $\Gc(i,l)\le C_\rho X/N$. On $|i-l|<\rho R$ use $\Jc(i,l,Y,Y)\le \Gc(i,Y)\Gc(l,Y)\le C X^2$ and \eqref{growth}. The normalized near contribution is at most $C\rho^{1+\gamma}$ for fixed $\rho>0$ and large $R$. This proves \eqref{xi}.

\subsection{Two bond derivatives}\label{derivatives}

Use a finite graph at any current set of nonnegative couplings. If $e$ has endpoints $u,v$, write $\sum_{(u,v)\in\vec e}$ for the sum over its two orientations. For each orientation and a site $a$, expose $C=C_{ua}$ under $\PP^{ua,0}$. Put $H$ equal to the induced complement, $B=G_H$ and $D=G-B$, with zero extension of $G_H$ and $J_H$ at deleted sites. Use $M_e=\partial_{K_e}G$.

\begin{lem}[Response identities, cf.\ {\cite[Lemma 8.1]{H}}]\label{response}
For arbitrary sites, including repeated labels,
\begin{align}
 M_e(a,z)
 &=\sum_{(u,v)\in\vec e}G(u,a)\E^{ua,0} B(v,z),\label{paird}\\
 \partial_{K_e}J(a,z,w,b)
 &=\sum_{(u,v)\in\vec e}G(u,a)\E^{ua,0}
 \left[J_H(v,z,w,b)+\sum_{\mathrm{cyc}}B(v,z)D(w,b)\right].
 \label{Jd}
\end{align}
The three cyclic terms permute $z,w,b$ with multiplicity.
\end{lem}
\begin{proof}
Let $Z(h)$ be the finite partition function for the additional field $S(h)$ in the uniform spin normalization. Write $\Phi_G(h)=Z(h)/Z(0)$, and define $\Phi_B$ analogously on $H$, restricting the field there. Set $m_H(v;h)=\partial_{h_v}\log\Phi_B(h)$, zero if $v$ was deleted.

For $h\ge0$ add a ghost spin at $\star$ with bonds $h_j$ to all vertices $j$. The new zero-field partition function is $Z(0)\Phi_G(h)$ by spin-flip symmetry. In this augmented graph $\partial_{h_a}\av{S_uS_v}_h$ is the covariance of $S_u S_v$ and $S_a S_\star$. By \eqref{Jdef} and \eqref{meet}, it is the sum of the disconnection weights for $ua\mid v\star$ and $va\mid u\star$. Consider the first orientation. On disconnection the component of $u,a$ has no occupied ghost bond. The interior weight for a given vertex set $C$ is exactly its zero-field connected weight. The two complementary partition functions, one carrying $v\star$, contribute
\[
 Z_H(0)^2\Phi_B(h)^2 m_H(v;h).
\]
If $v\in C$ this vanishes. Divide by $Z(0)^2\Phi_G(h)^2$. The corresponding zero-field multiplier for the interior weight is $Z_H(0)^2/Z(0)^2$, which is the multiplier in $G(u,a)\PP^{ua,0}$. This proves
\begin{equation}\label{ghost}
 \partial_{K_e}\partial_{h_a}\log Z(h)
 =\sum_{(u,v)\in\vec e}G(u,a)\E^{ua,0}
 \left[m_H(v;h)\left(\frac{\Phi_B(h)}{\Phi_G(h)}\right)^2\right].
\end{equation}
Both sides are analytic at zero, so the identity on the positive orthant determines the derivatives there. The odd factor has first and third derivatives $B$ and $-2J_H$. The even factor has value one and Hessian $-2D$ there. Differentiate once for \eqref{paird}. Differentiate three times and multiply by $-1/2$ for \eqref{Jd}. There are three choices of the single derivative on the odd factor, even for coincident labels.
\end{proof}

Every term on the right of \eqref{Jd} is nonnegative by \eqref{Jpos} and entrywise $D\ge0$. In particular $J$ is increasing in the bonds for site arguments. This is the fourth-order monotonicity of Camia, Jiang and Newman, for which the corrected proof is in \cite{CJN}. The calculation here uses \eqref{ghost} directly. On weakened or depleted subgraphs of the critical lattice we have $J\le\Jc$. For a deleted argument this follows from the zero extension, and for surviving arguments one can first restore the missing sites as isolated spins.

In \eqref{Jd} use $J(a,z,z,w)=G(a,z)G(z,w)$. One of the two terms $B(v,z)D(z,w)$ combines with $J_H(v,z,z,w)$ to give $B(v,z)G(z,w)$. Cancel by \eqref{paird}. Since $D(z,z)=\ind_{\{z\in C\}}$ we obtain
\begin{equation}\label{cancel}
 \sum_{(u,v)\in\vec e}G(u,a)\E^{ua,0}
 \left[B(v,z)D(z,w)+B(v,w)\ind_{\{z\in C\}}\right]
 =G(a,z)M_e(z,w).
\end{equation}

\subsection{Restoring the cut and sampling two components}\label{restore}

Take a symmetric free box $\Lambda_m$ containing $V$ in its interior. Fix $\crit/2\le\beta<\crit$. On every bond $e$ between layers $-1$ and $0$ in coordinate one, set $K_e=\lambda\beta$ for $0\le\lambda\le1$, keeping all other couplings at $\beta$. Denote the pair matrices at the two endpoints of this path by $G^0,G^1$ and put $\Delta G=G^1-G^0$. Without superscripts the correlations refer to the interpolation parameter. In estimates involving these boxes the convention $o_{\mathrm{it}}(1)$ means that the absolute value has zero upper limit in the order
\begin{equation}\label{limits}
 \limsup_{R\to\infty}\ \limsup_{\beta\uparrow\crit}\ \limsup_{m\to\infty}.
\end{equation}
Here $R$ follows the sequence in \eqref{bad}. Fixed geometric parameters are held fixed throughout \eqref{limits}. Figure~\ref{cutdiagram} shows the two observation sets used below.
% --- cutfigure ---
\begin{figure}[htbp]
 \centering
 \setlength{\unitlength}{1pt}
 \begin{picture}(388,116)
  \footnotesize
  \color{black!39}
  \linethickness{.4pt}
  \multiput(18,32)(0,16){4}{\line(1,0){132}}
  \multiput(194,32)(0,16){4}{\line(1,0){176}}
  \multiput(18,32)(44,0){9}{\line(0,1){48}}
  \multiput(18,32)(44,0){9}{\circle*{2.8}}
  \multiput(18,48)(44,0){9}{\circle*{2.8}}
  \multiput(18,64)(44,0){9}{\circle*{2.8}}
  \multiput(18,80)(44,0){9}{\circle*{2.8}}
  \color{ink}
  \linethickness{.9pt}
  \multiput(150,32)(0,16){4}{\line(1,0){44}}
  \put(172,111){\makebox(0,0){$\lambda\beta$}}
  \multiput(172,26)(0,6){13}{\line(0,1){3}}
  \put(194,24){\line(0,1){70}}
  \multiput(194,32)(0,16){4}{\circle*{4}}
  \put(194,101){\makebox(0,0){$P$}}
  \put(150,17){\makebox(0,0){$-1$}}
  \put(194,17){\makebox(0,0){$0$}}
  \put(238,17){\makebox(0,0){$1$}}
  \put(357,17){\makebox(0,0){$x_1\ \longrightarrow$}}
  \color{link}
  \put(50,37){\framebox(68,38){}}
  \multiput(62,48)(44,0){2}{\circle*{6}}
  \multiput(62,64)(44,0){2}{\circle*{6}}
  \put(84,101){\makebox(0,0){Target $\supp f$}}
  \put(270,37){\framebox(68,38){}}
  \multiput(282,48)(44,0){2}{\circle{6}}
  \multiput(282,64)(44,0){2}{\circle{6}}
  \put(304,101){\makebox(0,0){Noisy observations $S$}}
 \end{picture}
 \caption{A section of the interpolation. Every bond crossing the dashed line has coupling $\lambda\beta$. At $\lambda=0$ the target is disconnected from both the plane $P$ and the noisy observations $S$. The exact predictor uses $P$. The noisy predictor uses $S$, at a fixed positive distance from $P$ in rescaled units. The two predictors are compared after the volume and scale limits.}
 \label{cutdiagram}
\end{figure}
% --- end cutfigure ---

For an oriented cut edge $(u,v)$ and $a,z\in V$, first expose $C=C_{ua}$ as above and then, on $H$, sample $C'=C_{vz}$ with law $\PP_H^{vz,0}$. Define a finite measure $\nu$ by
\begin{equation}\label{joint}
 \int F_*\dd\nu=
 \frac{\beta}{NX}\int_0^1\sum_{e\ \mathrm{cut}}\sum_{(u,v)\in\vec e}
 \sum_{a,z\in V}G(u,a)\E^{ua,0}\!\left[B(v,z)\E_H^{vz,0} F_*\right]\dd\lambda .
\end{equation}
The weight is zero whenever a requested component cannot be sampled. This measure is symmetric under exchange of $(u,a,C)$ and $(v,z,C')$. Indeed, for specified disjoint vertex sets $A,A'$ the product of the interior connected double-current weights is multiplied by $Z_{(A\cup A')^c}^2/Z^2$, with all edges leaving either component vacant. The sum includes both orientations. By \eqref{paird} its $(a,z)$ marginal is $\Delta G(a,z)/(NX)$. The mass at each $z$ is at most $C/N$, and the total mass is bounded by a constant.

Write
\[
 \ell(w)=D(w,Y)/X,\qquad p(w)=B(w,Y)/X,\qquad w\in V .
\]
Both are nonnegative and bounded uniformly, by comparison with the critical row sum. For any deterministic nonnegative $r(z,w)$ on $V^2$ keep just the $B(v,z)D(w,b)$ term in \eqref{Jd}. Summing $a,b$ over $V$ and integrating the derivative gives
\begin{equation}\label{diffuse}
 \int\sum_{w\in V}r(z,w)\ell(w)\dd\nu
 \le \frac{1}{NX^2}\sum_{z,w\in V}r(z,w)\Jc(Y,z,w,Y).
\end{equation}
In particular the left side for $r(z,w)=\Gc(z,w)/X$ is at most $C\xi_R$. A second estimate, keeping the first nonnegative term of \eqref{cancel}, is
\begin{equation}\label{pointloss}
 \int \ind_{\{z=z_0\}}D(z_0,w)\dd\nu
 \le \frac C N \Delta G(z_0,w)\qquad(z_0,w\in V).
\end{equation}
Here $\sum_{a\in V}G(a,z_0)\le CX$ before integrating.

\subsection{Loss at the sampled endpoint}\label{atend}

The endpoint $z$ is sampled with a weight depending on the first deletion. Estimate \eqref{diffuse} alone does not allow one to replace $w$ by this $z$. We first prove
\begin{equation}\label{mixed}
 \int\ell(z)p(z)\dd\nu\le C\sqrt{\xi_R}.
\end{equation}
Hold fixed $\lambda,(u,v),a,C$. When $B(v,Y)>0$, conditionally $z$ has law $B(v,z)/B(v,Y)$ on $V$. Write $\E_*$ for conditional expectation over $z,C'$. For
$Z_*=X^{-1}\sum_{w\in C'\cap V}\ell(w)$, the visit identities give
\begin{align*}
 \E_* Z_*&=\frac{\sum_{w\in V} B(v,w)\ell(w)B(w,Y)}{X B(v,Y)}
           =\E_*[\ell(z)p(z)],\\
 \E_* Z_*^2
 &\le \frac{2\sum_{w,y\in V} B(v,w)\ell(w) B(w,y)\ell(y) B(y,Y)}
              {X^2 B(v,Y)}
 \le C\E_*\left[\sum_{y\in V}\frac{\Gc(z,y)}{X}\ell(y)\right].
\end{align*}
The two leading terms in \eqref{visit2} agree after exchanging $w,y$. The last bound retains $B(v,w)$ and uses $B(y,Y)\le C X$. Integrating, applying \eqref{diffuse} and using Cauchy--Schwarz for a measure of bounded mass proves \eqref{mixed}.

\begin{lem}\label{endpointlemma}
Let $S\subset V$ lie in the positive half-space $z_1\ge hR$ for some fixed $h>0$, with its $hR/2$ neighbourhood contained in $V$. Then
\begin{equation}\label{atendpoint}
 \int\ind_{\{z\in S\}}\ell(z)\dd\nu=o_{\mathrm{it}}(1).
\end{equation}
\end{lem}
\begin{proof}
Fix $0<\rho<\min(h/4,1/2)$. For $z\in S$ and $|w-z|\le\rho R$, let $\theta$ reflect in layer zero. Then
\begin{equation}\label{planebound}
 0\le\Delta G(z,w)\le G^1(z,\theta w)\le C_h g_R.
\end{equation}
To see the middle inequality, condition in the full box on the spins of the plane. The conditional covariance in the strict positive half is at most its free two-point function by \cite[Corollary 1.3]{DSS}, hence at most $G^0(z,w)$ by monotonicity. The expectation of the product of conditional means is $G^1(z,\theta w)$ by reflection and conditional independence. The last inequality uses \eqref{comp}. This argument needs reflection symmetry only in the full box.

For fixed $R$ take $\beta$ sufficiently close to $\crit$ and then $m$ sufficiently large to have $\sum_{|w-z|\le\rho R}G^1(z,w)\ge X_{\rho R}/2$ simultaneously for these finitely many $z$. At every intermediate parameter $G\ge G^0$ entrywise. Equations \eqref{slide} and \eqref{planebound} imply
\[
 X^{-1}\sum_{|w-z|\le\rho R}G(z,w)\ge c\rho^2-C_h\rho^3\ge c'\rho^2
\]
for small fixed $\rho$ and all sufficiently large $R$. Multiply by $\ell(z)\ind_{\{z\in S\}}$ and integrate. In $G=B+D$, the $B$ part is bounded by \eqref{mixed}. For the $D$ part bound $\ell$ by a constant and sum \eqref{pointloss} over $z_0\in S$ and its $O(\rho^3N)$ neighbours, using \eqref{planebound}. After division by $X$ that part costs at most $C_h\rho^3$. Hence
\[
 c'\rho^2\int\ind_{\{z\in S\}}\ell(z)\dd\nu
 \le C\sqrt{\xi_R}+C_h\rho^3.
\]
Take \eqref{limits} and then send $\rho$ to zero.
\end{proof}
% --- end endpoint ---
% --- noise ---
\section{Noisy observation and random erasure}\label{noise}

Keep \eqref{bad}, \eqref{notation} and the set $S$ from Lemma~\ref{endpointlemma}. For any covariance $B$ of a weakened or depleted finite graph, extend it by zero as before. Matrix operations in this section use its restriction to $V$ unless indicated otherwise. Write $E_S$ for the diagonal projection onto the observed sites $S$.

\subsection{A pointwise bound for the predictor}\label{resolvent}

For $t>0$ define
\begin{align}
 P_t^B&=B(I+(t/X)E_S B)^{-1},\label{pres}\\
 P_t^B(f,f)&=\min_{\supp b\subset S}
       \big\{B(f-b,f-b)+(X/t)\norm b_2^2\big\}.\label{cost}
\end{align}
The two definitions agree by the normal equations. Indeed the optimizer is $b=(t/X)E_S P_t^B f$. The inverse exists even if $B$ is singular, as the diagonal blocks in the splitting by $S$ are a positive definite block and the identity, with one off-diagonal block zero. Set $P_0^B=B$. For $v$ anywhere in the full box use the extension
\begin{equation}\label{extension}
 (P_t^B f)_v=B(v,\cdot)\big[f-(t/X)E_SP_t^B f\big],
\end{equation}
where the row on the right is restricted to $V$. This agrees with \eqref{pres} on $V$. Such rows are needed because the cut extends beyond $V$.

\begin{lem}\label{row}
For $i,j\in V$ and $t\ge0$,
\begin{equation}\label{rowbound}
 |P_t^B(i,j)|\le C_L(1+t)^2\Gc(i,j).
\end{equation}
In particular all absolute row sums of $P_t^B/X$ are bounded by $C_L(1+t)^2$ on $V$.
\end{lem}
\begin{proof}
Put $A=B/X$, $E=E_S$, $Q=P_t^B/X$ and
$k(x)=\ind_{\{|x|\le 2LR\}}\Gc(x)/X$. Equations \eqref{growth} and \eqref{comp} imply
\[
 k(x)\le C_L R^{-1-\gamma}(1+|x|)^{-2+\gamma},\qquad
 \norm{k}_1\le C_L,\qquad \norm{k}_{3/2}\le C_L/R .
\]
For the last estimate sum the $3/2$ power over shells. The sum of the powers of the radii up to $2LR$ is bounded by $C_L R^{3\gamma/2}$ since $\gamma>0$. Also $k(i-j)\ge c_L/N$ on $V^2$. In each summand of $(AEA)_{ij}$ one displacement is at least $|i-j|/2$. The corresponding kernel factor is at most $C k(i-j)$ by \eqref{comp} and \eqref{slide}. Summing the other factor gives $(AEA)_{ij}\le C_L k(i-j)$.

Using the resolvent once on each side gives
\[
 Q=A-tAEA+t^2 A E Q E A .
\]
The variational formula gives $0\preceq Q\preceq A$, whence $0\preceq AEQEA\preceq AEAEA$. The diagonal of $AEAEA$ is at most $(k*k*k)(0)\le\norm k_{3/2}^3\le C_L/N$ by Young's inequality. Cauchy--Schwarz for the positive semidefinite matrix $AEQEA$ bounds every entry in absolute value by $C_L/N$. These estimates prove \eqref{rowbound}.
\end{proof}

\subsection{Two identities for deleting a component}\label{erasure}

Sample two independent sourceless currents on the graph of $B$. Run independent Poisson clocks of rate $1/X$ on sites $l\in S$. Erase every component hit by time $s$ and write $B_s$ for the zero-extended covariance on the remaining induced graph, with $B_0=B$. The operation is on the whole graph. Exposing the components meeting the rung sites, including all vacant edges leaving them, leaves independent sourceless currents on the remainder. Thus one can instead sample a fresh pair on the remaining graph at each ring, with a zero jump at an absent site.

For a site $v$ anywhere in the full graph and $z\in V$,
\begin{equation}\label{kill}
 \E B_t(v,z)=B(v,z)\E_B^{vz,0}\exp\{-t|C_{vz}\cap S|/X\}.
\end{equation}
In fact, first fix the set of sites hit by a clock. In the unexposed graph replacing one of the two vacuum partition functions by a $vz$ partition multiplies its weight by the remaining pair correlation. This counts precisely the marked configurations whose component avoids the specified sites. Averaging the avoidance probability over the clocks gives \eqref{kill}.

Let $A$ now denote the pair matrix just before a ring at $l$, and let $D_l A$ be the random decrease when the vacuum component of $l$ is removed. Use $\E_l$ for conditional expectation over this jump. Then
\begin{align}
 \E_l D_l A&=A_{\cdot l} A_{l\cdot},\label{rankone}\\
 \E_l[((D_l A)Y)_i^2]&\le A(i,l)J_A(i,l,Y,Y).\label{jump}
\end{align}
The first formula follows from \eqref{visit} using a single prescribed erased site. For the second, put $A^{(l)}=A-D_l A$. For fixed $a,b,i,l$, exposing the vacuum component of $l$ first and applying \eqref{visit} on its complement gives
\[
 A(a,b)\PP^{ab,0}(i\in C_{ab},\ l\notin C_{ab})
 =\E_l[A^{(l)}(a,i)A^{(l)}(i,b)].
\]
Subtract this from $A(a,i)A(i,b)$. The result is the weight of visits to both $i,l$ in the marked pair. On expanding with \eqref{rankone} we get
\[
 A(i,l)[A(a,i)A(b,l)+A(a,l)A(b,i)]
   -\E_l[(D_l A)_{ia}(D_l A)_{ib}].
\]
Alternatively compute the same weight by \eqref{visit2}, denoting the pair after deleting the marked component $C_{ab}$ by $A'$. Equating the two corrections and using \eqref{loss} yields
\begin{equation}\label{polarjump}
 \E_l[(D_l A)_{ia}(D_l A)_{ib}]
 =A(a,b)\E^{ab,0}[(A(i,l)-A'(i,l))^2]
 \le A(i,l)J_A(i,l,a,b).
\end{equation}
Multiplication by $Y_aY_b$ and summation give \eqref{jump}. The formulas include repeated labels. When a required site is absent the corresponding zero-extended expressions vanish.

\subsection{An error relative to a single row}\label{relativerow}

\begin{lem}\label{rowlemma}
For fixed $t\ge0$, uniformly over the initial graphs above and all tests $|f|\le Y$,
\begin{equation}\label{relative}
 \left|\E(B_t f)_v-(P_t^B f)_v\right|
       \le C_{L,t}\sqrt{\xi_R}\, B(v,Y)
       \qquad(v\in\Lambda_m).
\end{equation}
\end{lem}
\begin{proof}
Write $Q=P_t^B/X$, $L_s=B_s/X$ on $V$. For $0\le s\le t$ put
\[
 b_s=f-(t-s)E_S Q f,\qquad e_s=L_s b_s-Q f.
\]
The resolvent identity gives $e_0=0$, and \eqref{rowbound} gives $|b_s|\le C_{L,t}Y$. The conditional drift of $L_s$ per unit time is $-L_s E_S L_s$ by \eqref{rankone}. Since $\dot b_s=E_SQf$, the drift of $e_s$ is $-L_s E_S e_s$.

For $i\in V$ write $m_i(s)=\E[e_s(i)^2]$ and $m_*(s)=\max_{i\in V}m_i(s)$. Applying the finite-state jump generator to the square gives
\[
 m_i'(s)=-2\sum_{l\in S}\E[e_s(i)L_s(i,l)e_s(l)]
      +X^{-3}\sum_{l\in S}\E\,\E_l[((D_l B_s)b_s)_i^2].
\]
The last factor $X^{-3}$ includes two inverse powers for the jump size and one for the clock rate. The jump contribution is at most $C_{L,t}\xi_R$ by entrywise nonnegativity of $D_lB_s$, \eqref{jump}, monotonicity from \eqref{Jd} and \eqref{xi}. For the first sum, use $0\le L_s(i,l)\le\Gc(i,l)/X$ and Cauchy--Schwarz to bound the absolute value by $C_Lm_*(s)$. Integrate first and then take the maximum over $i$. Gronwall's inequality gives
$\sup_{0\le s\le t}m_*(s)\le C_{L,t}\xi_R$.

For arbitrary $v\in\Lambda_m$ define $e_s(v)=B_s(v,b_s)/X-(P_t^B f)_v/X$. By \eqref{extension}, $e_0(v)=0$. The same calculation for its first moment gives
\[
 \frac{\mathrm d}{\mathrm ds}\E e_s(v)
 =-X^{-1}\sum_{l\in S}\E[B_s(v,l)e_s(l)].
\]
Use $0\le B_s(v,l)\le B(v,l)$ and the second moment bound only at sites $l\in V$. Integration gives $|\E e_t(v)|\le C_{L,t}\sqrt{\xi_R}B(v,Y)/X$. Since $b_t=f$, this proves \eqref{relative}. Retaining the actual row sum on the right permits us to integrate this error even for far exterior rows.
\end{proof}

\subsection{A lower bound after integration}\label{signsub}

\begin{prop}\label{signprop}
Let $0\le f\le Y$ be supported in $x_1<0$, with $S$ as in Lemma~\ref{endpointlemma}. For fixed $t>0$ the interpolation from $G^0$ to $G^1$ satisfies
\begin{equation}\label{noisesign}
 P_t^{G^1}(f,f)\ge G^0(f,f)-NX\,o_{\mathrm{it}}(1).
\end{equation}
\end{prop}
\begin{proof}
At the cut the prediction cost is $G^0(f,f)$ by disconnection. At a general parameter write
\[
 W=f-(t/X)E_S P_t^G f,\qquad
 r_a(C)=f_a\exp\{-t|C\cap S|/X\}.
\]
Here $W$ denotes the vector of residual coefficients. Differentiating the optimum in \eqref{cost} with respect to a cut bond gives $M_e(W,W)$ by the normal equations. Consequently
\[
 \frac{P_t^{G^1}(f,f)-G^0(f,f)}{NX}
 =\int W_a W_z\dd\nu .
\]
To obtain the sign compare with $\int r_a(C)r_z(C')\dd\nu\ge0$. Symmetry of \eqref{joint} gives the exact cancellation
\begin{equation}\label{replace}
 \int\big[W_aW_z-r_a(C)r_z(C')\big]\dd\nu
 =\int[W_a+r_a(C)][W_z-r_z(C')]\dd\nu .
\end{equation}
Lemma~\ref{row} bounds the first bracket on the right, which is fixed conditionally on $\lambda,(u,v),a,C$. In the second bracket replace $W_z$ by $W_z^B=f_z-(t/X)(E_S P_t^B f)_z$, where $B$ is the pair matrix after removing $C$. The resolvent identity with the order of factors displayed is
\[
 P_t^G-P_t^B=(I-(t/X)P_t^B E_S)D(I-(t/X)E_SP_t^G).
\]
Since $D$ is entrywise nonnegative, \eqref{rowbound} gives
\[
 |W_z-W_z^B|\le C_{L,t}\ind_{\{z\in S\}}
 \left(\ell(z)+\sum_{w\in V}\frac{\Gc(z,w)}{X}\ell(w)\right).
\]
The first term has vanishing integral by \eqref{atendpoint}, the second by \eqref{diffuse} and \eqref{xi}.

Finally, condition on $\lambda,(u,v),a,C$. The unnormalized sum $\sum_{z\in V} B(v,z)W_z^B$ equals $(P_t^B f)_v$ by \eqref{extension}. By \eqref{kill} the corresponding sum with $\E_H^{vz,0}r_z(C')$ instead of $W_z^B$ equals $\E(B_t f)_v$. The difference is at most $C_{L,t}\sqrt{\xi_R}B(v,Y)$ in absolute value by Lemma~\ref{rowlemma}. The factor $B(v,Y)$ restores the total mass of $\nu$ on integrating the remaining variables. Hence the right side of \eqref{replace} is $o_{\mathrm{it}}(1)$, proving \eqref{noisesign}.
\end{proof}

\begin{rem}\label{finitewarning}
The error in \eqref{noisesign} matters. On the three-site chain $-1,0,1$ with bond hyperbolic tangents $p,q>0$, cut the left bond, predict $S_{-1}$ and observe only site $1$. The cut cost is one and the full noisy cost is $1-tp^2q^2/(X+t)<1$. Also the loss matrix $D$ need not be positive semidefinite. On a single bond of correlation $q>0$, deleting its first site gives $D_{11}=1$, $D_{22}=0$, $D_{12}=D_{21}=q$, of determinant $-q^2$. Both distinctions are used in the proof.
\end{rem}
% --- end noise ---
% --- transfer ---
\section{From planar prediction to a Coulomb covariance}\label{transfer}

We keep the sequence in \eqref{bad}. This section uses \eqref{noisesign} only for fixed $t$ and fixed positive distance of the observed set from the plane in rescaled coordinates. The following is the consequence needed for the descent argument.

\begin{prop}\label{tangent}
From any sequence obeying \eqref{bad} one can extract a subsequence with
\begin{equation}\label{fourratio}
 \frac{\Fc(p/R)}{X_R}\longrightarrow \frac{c_*}{\norm p_2^2}\quad(p\ne0),
 \qquad \frac{X_{2R}}{X_R}\longrightarrow 4
\end{equation}
for a positive constant $c_*$.
\end{prop}

\subsection{The limiting spectrum and the plane trace}\label{trace}

Write $W_R(p)=\Fc(p/R)/X_R$ in $[-\pi R,\pi R]^3$. Equations \eqref{fx}, \eqref{high}, \eqref{slide} and \eqref{growth} give
\begin{equation}\label{majorant}
 c\min\big(|p|^{-2},|p|^{-1-\gamma}\big)
 \le W_R(p)\le C\max\big(|p|^{-2},|p|^{-1-\gamma}\big),\qquad p\ne0 .
\end{equation}
For $|p|\le R$ compare $X_{R/|p|}$ with $X_R$. On the remaining part of the period use $\Fc(p/R)\as 1$ and $c R^{1+\gamma}\le X_R\le C R^2$. The derivative estimate \eqref{smooth} before passage to criticality gives local equicontinuity on every compact subset away from zero, by integration along short segments and passage to the limit. Extract a locally uniformly converging subsequence with limit $W>0$ satisfying \eqref{majorant}. It inherits all signed coordinate permutation symmetries.

For a real $f\in C_c^\infty(\R^3)$ let $f_R(v)=f(v/R)$ and
\[
 \mathfrak f_R(p)=R^{-3}\sum_{v\in\Z^3} f_R(v)e^{-ip\cdot v/R}.
\]
On the central period the functions converge pointwise to $\widehat f$ and are bounded by $C_j(1+|p|)^{-j}$ for every fixed $j$. Indeed one can difference $j$ times in a direction of maximal frequency, using $|e^{ip_i/R}-1|\ge 2|p_i|/(\pi R)$ for $|p_i|\le\pi R$.

Write $p=(s,k)$ with $k\in\R^2$. For $k\ne0$ set
\begin{align*}
 K_R(k)&=\int_{-\pi R}^{\pi R} W_R(s,k)\dd_*s,
 &M_{R,f}(k)&=\int_{-\pi R}^{\pi R}W_R(s,k)\mathfrak f_R(s,k)\dd_*s,\\
 K(k)&=\int_{\R} W(s,k)\dd_*s,
 &M_f(k)&=\int_{\R}W(s,k)\widehat f(s,k)\dd_*s .
\end{align*}
The index of $K_R$ here is the scale and is unrelated to the layer index of \eqref{Km}. Dominated convergence for fixed $k\ne0$ follows from \eqref{majorant}. In particular
\begin{equation}\label{ktail}
 K(k)\le
 \begin{cases}
 C|k|^{-1},&0<|k|\le1,\\
 C|k|^{-\gamma},&|k|\ge1 .
 \end{cases}
\end{equation}
The strict improvement over linear growth in \eqref{growth} is used for integrability at large longitudinal frequency.

Let $\calP_P^j$ denote exact prediction from the entire plane $P$ in the finite box with endpoint graph $j=0,1$ as in Section~\ref{restore}. Define
\[
 \norm f_W^2=\int_{\R^3}W(p)|\widehat f(p)|^2\dd_*p .
\]
Then along the chosen subsequence
\begin{equation}\label{planeid}
 \lim_R\lim_{\beta\uparrow\crit}\lim_{m\to\infty}
 \frac{\calP_P^1(f_R,f_R)}{NX}
 =\calQ(f,f):=\norm f_W^2-
       \int_{\R^2}\frac{|M_f(k)|^2}{K(k)}\dd_*k .
\end{equation}

To verify the normalization, first take the infinite-volume limit at fixed $\beta<\crit$ as in Section~\ref{planelemma}. For an $\ell^2$ predictor $d$ on the plane, the normalized cost is
\[
 \int_{[-\pi R,\pi R]^3}
 \frac{F_\beta(p/R)}{X_R}
 \big|\mathfrak f_R(s,k)-R^{-3}\widehat d(k/R)\big|^2\dd_*p .
\]
The factor $R^{-3}$ in front of the plane transform comes from the bulk normalization. At fixed $R,\beta$ the density is bounded above and below by positive constants. The rescaled plane predictors exhaust $L^2$ of the transverse period, with conjugate symmetry for real data. Minimize frequency by frequency in $k$ to get the finite-period version of the right side of \eqref{planeid}. The limit $\beta\uparrow\crit$ at fixed $R$ follows from $F_\beta(q)\le C|q|^{-2}$ and convergence off zero. Then take $R\to\infty$ using \eqref{majorant} and rapid decay, extending integrands by zero outside the central periods. In both limits Cauchy--Schwarz bounds the projection density by the longitudinal integral of the full cost density at $d=0$. Its majorant is integrable in three dimensions. This proves \eqref{planeid} and its polarized version without defining an inverse of a critical covariance on an infinite plane.

The variational form of \eqref{planeid} is
\begin{equation}\label{planeinf}
 \calQ(f,f)=\inf_{d\in C_c^\infty(\R^2)}
           \norm{f-\delta_0\otimes d}_W^2 .
\end{equation}
The minimizing frequency function is $M_f/K$ in $L^2(K(k)\dd_*k)$. The transforms of smooth compactly supported transverse tests are dense there. First truncate in frequency away from zero and infinity, smooth on annuli and invert to obtain Schwartz functions. Cut them off in space, using \eqref{ktail} and convergence in the Schwartz topology. Conjugate symmetry can be preserved at each step. For each such $d$ the plane distribution in \eqref{planeinf} is also approximable in the covariance norm from the strict positive side. Indeed take $b_h(x)=h^{-1}\rho(x_1/h)d(x_2,x_3)$ where $\rho\in C_c^\infty(1,2)$ is nonnegative and has integral one. The Fourier transform is $\widehat\rho(hs)\widehat d(k)$, and dominated convergence applies against $W(s,k)|\widehat d(k)|^2\dd_*p$.

\subsection{Decoupling of the residuals}\label{decouple}
By Lemma~\ref{decreases} the form
\[
 \calA=\calP_P^0-\calP_P^1
\]
is positive semidefinite. Take $f\ge0$ with compact smooth support in the strict negative half-space. By disconnection $\calP_P^0(f_R,f_R)=G^0(f_R,f_R)$. For any real smooth compact test $b$ in the strict positive half-space take $S$ containing the support of $b_R$ with a fixed positive macroscopic separation from the plane, and $V$ large enough to meet Lemma~\ref{endpointlemma} and contain both supports. We may rescale $f$ so that $f_R\le Y$ by homogeneity. Applying \eqref{noisesign} and testing the minimization \eqref{cost} with $b_R$ gives
\[
 0\le \calA(f_R,f_R)
 \le G^1(f_R-b_R,f_R-b_R)+(X/t)\sum_v b_R(v)^2
                 -\calP_P^1(f_R,f_R)+NX\,o_{\mathrm{it}}(1).
\]
Divide by $NX$ and use \eqref{planeid} and the corresponding unprojected limit to get
\begin{equation}\label{limcost}
 0\le\limsup_R\limsup_{\beta\uparrow\crit}\limsup_{m\to\infty}
       \frac{\calA(f_R,f_R)}{NX}
 \le \norm{f-b}_W^2+t^{-1}\int b^2\dd^3x-\calQ(f,f).
\end{equation}
Send $t\to\infty$ for each \emph{fixed} $b$. Use $b=b_h$ from the end of Section~\ref{trace}, then let $h\downarrow0$, and finally take the infimum over $d$ in \eqref{planeinf}. The left side is independent of $b,t,h,L$ and equals zero. This order is essential since $\int b_h^2$ can grow as $h^{-1}$.

For a real smooth compact test $\psi$ supported in $x_1>0$, we have $\calP_P^0(f_R,\psi_R)=0$ by disconnection and
\[
 0\le\calA(\psi_R,\psi_R)
 \le G^0(\psi_R,\psi_R)\le G^1(|\psi_R|,|\psi_R|)\le C_\psi NX.
\]
Cauchy--Schwarz for $\calA$, followed by \eqref{planeid}, proves
\begin{equation}\label{markov}
 \calQ(f,\psi)=0.
\end{equation}
Any compact smooth real test on the left is the difference of two nonnegative such tests, using a smooth majorant. Thus \eqref{markov} holds for all pairs on opposite open sides. The subsequence determining $W$ was chosen independently of the tests.

\subsection{One longitudinal decay rate}\label{onerate}

For $z\in\R$ and $k\ne0$ put $K_z^*(k)=\int_{\R}e^{isz}W(s,k)\dd_*s$, so $K_0^*=K$. Approximate transverse tests on the layers $-a$ and $b$ for $a,b>0$ as above, using mollifiers that stay on their respective sides. By \eqref{markov},
\begin{equation}\label{multip}
 K_{a+b}^*(k)=K_a^*(k)K_b^*(k)/K(k).
\end{equation}
Indeed the multiplier difference integrates to zero against every product of a transverse test transform and a conjugated test transform, by complexification. It is continuous off zero by \eqref{majorant}, and bounded in absolute value by $2K$. Spatial cutoff extends the assertion to Schwartz tests by \eqref{ktail}. Taking transforms supported in arbitrary small balls off the origin proves the pointwise identity there.

For fixed $k\ne0$, the function $K_z^*/K$ of $z\ge0$ is continuous and real by evenness in $s$, equals one at zero, and tends to zero at infinity by integrability in $s$. It is strictly positive since by \eqref{multip} its value at $z$ is the $2^j$th power of its value at $z/2^j$. Taking logarithms in \eqref{multip} yields $\exp(-m(k) z)$ with $m(k)>0$. Fourier uniqueness gives
\begin{equation}\label{lorentz}
 W(s,k)=\frac{2m(k)K(k)}{s^2+m(k)^2}.
\end{equation}

\begin{proof}[Completion of the proof of Proposition~\ref{tangent}]
By \eqref{lorentz} and cubic symmetry $1/W$ is affine in each coordinate square separately on the positive octant. Interpolating successively at two fixed positive values of each coordinate square writes it as a single polynomial of degree at most one in each of those three variables. Along every positive ray, \eqref{majorant} bounds $1/W(p)$ by $C|p|^2$ at infinity. The homogeneous parts of degree greater than two in $p$ therefore vanish on every positive ray, and hence identically. The constant term vanishes by the lower bound on $W$ near zero. Symmetry and continuity give
\[
 W(p)=c_*/\norm p_2^2,\qquad c_*>0,\qquad p\ne0 .
\]
As in Lemma~\ref{rigid}, now using \eqref{majorant}, the measures $X_R^{-1}\sum_v\Gc(v)\delta_{v/R}$ converge vaguely to $c_*\dd^3x/(4\pi\norm x_2)$. Every fixed cube has boundary of zero limiting mass. The limiting mass of the unit cube is one by normalization. Dilation by two multiplies this mass by four. This proves \eqref{fourratio}.
\end{proof}
% --- end transfer ---
% --- propagation ---
\section{Propagation to every radius}\label{propagation}

We finish the proof of Theorem~\ref{ng}(i) by the descent argument of \cite[Sections 7--8]{NN}. The preceding section replaced a locality argument for an inverse covariance by the explicit planar relation \eqref{multip}. The only consequence of that section we now need is the ratio in \eqref{fourratio}.

\subsection{Stopping at a slower doubling}
Fix $\alpha=7/4$. The relevant conditions are $3/2<\alpha<2$. Proposition~\ref{tangent} implies that for every sufficiently large dyadic $r$,
\begin{equation}\label{slow}
 X_{2r}\le 2^\alpha X_r
 \quad\Longrightarrow\quad
 \inf_{\diam\{x_i\}\le20r}\Jc(x_1,x_2,x_3,x_4)\ge c g_r^2
\end{equation}
for one $c>0$. Otherwise choose a sequence satisfying the premise with the normalized infimum tending to zero and take almost-minimizers. Proposition~\ref{tangent} with $K=20$ gives a subsequential doubling ratio of four, contradicting $2^\alpha<4$.

Given large dyadic $R$, test $R,R/2,R/4,\ldots$ down to the fixed threshold in \eqref{slow}. Stop at the first tested radius $r$ with the premise of \eqref{slow}. If there is none, put $r=1$ and use point masses below. In either case
\begin{equation}\label{past}
 X_s/X_R\le C(s/R)^\alpha,\qquad r\le s\le R .
\end{equation}
Indeed for dyadic $r<s\le R/2$ iterate the failed tests from $s$ to $R/2$, whenever $s$ is above the threshold. At a stopped $r<R$ use $X_r\le X_{2r}$ and lose at most a fixed factor. For $r=R$ the assertion is immediate. In the default case the remaining bounded range of $s$ is absorbed into the constant. Monotonicity gives the result between dyadic radii.

\subsection{Transporting a lower bound twice}
Translate the desired quartet $A_1,\ldots,A_4$ into $\Lambda_{KR}$. Take a cube of centres $m$ with cardinality $N_0\as R^3$, placed so that every point of every $m+\Lambda_r$ is at distance comparable to $R$ from each mark, with constants depending on $K$. For instance use side $\lfloor R\rfloor$ centred near $(K+5)Re_1$. Let $U_m$ be the uniform probability on $m+\Lambda_r$ in the stopped case, and the point mass at $m$ in the default case. By \eqref{comp}, a row sum and \eqref{slow}, for $u$ in its support,
\begin{equation}\label{U}
 \Gc(A_i,u)\as_K g_R,\qquad
 \Gc(U_m,u)\le Cg_r,\qquad
 \Jc(U_m,U_m,U_m,U_m)\ge c g_r^2 .
\end{equation}
Indeed in the stopped case any four points of the support have diameter at most $2r$. In the default case $\Jc(m,m,m,m)=1$ and $g_1$ is a fixed positive number.

First use \eqref{transport} with slots $(A_2,U_m,U_m,A_3)$ and kernel $U_m\otimes U_m$. The quantity being squared is at least $c_K g_R^2g_r^2$. In the energy the four rows give at most $C_K g_R^2g_r^2$ and the two averaged edges give at most $C g_r^2$. Consequently
\begin{equation}\label{firsttransport}
 \Jc(A_2,U_m,A_3,U_m)\ge c_K g_R^2 .
\end{equation}
Apply \eqref{transport} again with the original quartet and kernel $\sum_m U_m\otimes U_m$. By \eqref{U} and \eqref{firsttransport} the left side is at least $c_K N_0^2 g_R^8$. The energy is at most
\[
 C_K g_R^4 \sum_{m,n}\Gc(U_m,U_n)^2.
\]
For fixed $m$ the part with $|m-n|<4r$ costs at most $C r^3g_r^2$, since the two averaged supports are within distance $6r$ and row sums are at most $C X_r$. For $s=4r,8r,\ldots$ up to $R$ the shell $s\le|m-n|<2s$ costs at most
\begin{equation}\label{shellcost}
 C s^3 g_s^2
 = C R^3g_R^2\,(X_s/X_R)^2(R/s)^3
 \le C' R^3g_R^2(s/R)^{2\alpha-3}
\end{equation}
by \eqref{comp} and \eqref{past}. The same estimate holds for the near part at $s=r$. Because $2\alpha-3>0$, the sum over $m,n$ is at most $C N_0^2g_R^2$. We conclude
\[
 c_K N_0^2g_R^8\le C_K \Jc(A_1,A_2,A_3,A_4)N_0^2g_R^6 .
\]
This proves \eqref{allscale} at dyadic radii. Rounding a general radius up to the next dyadic and using fixed-ratio comparisons proves Theorem~\ref{ng}(i). For each fixed $K$ the lower comparison extends to all $R\ge1$ after decreasing the constant. Indeed one can use the bound at the fixed threshold for the remaining bounded interval.
% --- end propagation ---
% --- conclusions ---
\section{Consequences for four spins, fields and slopes}\label{conclusions}

\subsection{Unequal separations}\label{unequal}

\begin{proof}[Proof of Theorem~\ref{ng}(ii)]
Write $R$ for the larger of one and the diameter of the four sites, and $r$ for the larger of one and the smallest diameter of any triple of labels. We prove
\begin{equation}\label{twoR}
 \Jc(x_1,x_2,x_3,x_4)\as \min_{ij\mid kl}\Gc(x_i,x_j)\Gc(x_k,x_l)
 \as g_R g_r .
\end{equation}
The first upper inequality is \eqref{Jpos}. For the other, take a diameter pair $a,b$ and denote the remaining sites by $c,d$. If $r=1$ or $|c-d|\ge r/4$, this pairing gives an upper bound $C g_R g_r$ by \eqref{comp}. Otherwise both $a$ and $b$ are at distance at least $3r/4$ from each of $c,d$, since every triple has diameter at least $r$. At least one of $a,b$ is at distance at least $R/4$ from both $c,d$ by the triangle inequality. Use a crossed pairing.

For the lower bound, if $r\ge R/10$ apply \eqref{allscale} and fixed-ratio comparisons. Otherwise relabel so $b,c,d$ form a triple of diameter at most $r$ and $a$ is the far point. Choose a cube of side comparable to $r$, at distances comparable to $r$ from $b,c,d$ and comparable to $R$ from $a$. For example translate a cube of radius $r$ by $3r e_1$ from $b$. Let $U$ be the uniform probability on it. In \eqref{transport} use slots $(a,b,c,d)$ and kernel $U\otimes U$. By \eqref{allscale} at the near scale and \eqref{comp}, the quantity being squared is at least $c_1 g_R g_r^3$. The energy is at most $C g_Rg_r^5$ because one row is far, three rows are near, and the two averaged edges each cost at most $C g_r$. Division proves the lower bound.
\end{proof}

For example, if two pairs have internal distances comparable to $r$ and mutual distance comparable to $R\gg r$, then the marked components of the two respective sourced currents meet with probability of order $(g_R/g_r)^2$ in the following precise sense. For each fixed quartet, \eqref{meet} computes the finite-volume probability as a ratio of moments. Its free exhaustion limit is $\Jc/(\Gc(x_1,x_2)\Gc(x_3,x_4))$, to which \eqref{twoR} applies. No identification of a nonlocal event under a limiting current measure is needed.

\subsection{Scaling limits of the spin field}

\begin{proof}[Proof of Theorem~\ref{ng}(iii)]
We give the tightness and moment details as the normalization matters. Each $\Phi_R$ is a random tempered distribution, since for fixed $R$ the defining sum is absolutely convergent on Schwartz tests and bounded by a Schwartz seminorm. For a real Schwartz test $f$ let $p(f)=\sup_x(1+|x|)^5|f(x)|$. Then
\begin{equation}\label{fieldbound}
 \E|\Phi_R(f)|^2\le C p(f)^2,\qquad
 \E|\Phi_R(f)|^{2j}\le (2j-1)!!\, C^j p(f)^{2j}.
\end{equation}
For the first inequality partition the lattice into blocks according to $v/R\in m+[0,1)^3$, $m\in\Z^3$. Each block contains at most $C R^3$ sites and each covariance row within it sums to at most $C X_R$. Its contribution has $L^2$ norm at most $C p(f)(1+|m|)^{-5}$ after normalization. Sum these norms. The same estimate with $|f|$ and the pairing bound \eqref{wick} give the second inequality, first for finitely many sites and then by absolute convergence.

The characteristic functionals are equicontinuous by \eqref{fieldbound}. By \cite[Lemma 5.2 and Theorem 2.3]{BDW} the laws are tight and have convergent subsequences in the strong topology on $\calS'(\R^3)$. Equivalently for subsequential convergence, extract a limit of the characteristic functionals on a countable dense set, extend it by the uniform continuity bound, then apply the continuity theorem. Polynomial moments of every fixed finite list of tested fields pass to a limit by uniform integrability, using higher orders of \eqref{fieldbound}.

Take $f_1,\ldots,f_4$ as in the statement. Their supports are contained in a fixed cube. By multilinearity, \eqref{allscale} and nonnegativity,
\[
 -\cum_4(\Phi_R(f_1),\ldots,\Phi_R(f_4))
 \ge \frac{2c g_R^2}{(R^3X_R)^2}\prod_{i=1}^4\sum_{x\in\Z^3}f_i(x/R).
\]
The product divided by $R^{12}$ tends to $\prod_i\int f_i>0$. As $g_R=X_R/R^3$, the powers cancel. This proves \eqref{tests}, also for disjoint supports, and the strict sign persists in every subsequential limit. A centred Gaussian field has zero fourth cumulants.
\end{proof}

\begin{cor}\label{othernorm}
Suppose along a sequence $R\to\infty$ the fields $c_R\Phi_R$ with deterministic real scalar factors converge in law on smooth compact tests to a nonzero field. The limit is non-Gaussian.
\end{cor}
\begin{proof}
Passing to absolute values of the factors does not affect the laws. A subsequence tending to zero would give the zero field by \eqref{fieldbound}. For a fixed nonnegative nonzero test, \eqref{comp} gives a uniform positive lower variance for $\Phi_R(f)$, since $R^{-3}\sum f(x/R)\to\int f>0$. Together with the fourth moment bound this gives $\PP(|\Phi_R(f)|>c)>c'$ for fixed positive $c,c'$ and large $R$, by Cauchy--Schwarz. Hence the factors cannot be unbounded along a tight sequence. The claimed conclusion follows by extracting a subsequence on which $|c_R|$ tends to a finite positive limit and applying \eqref{tests}.
\end{proof}

\subsection{The unaveraged spectral derivative}

\begin{proof}[Proof of Theorem~\ref{slope}]
If \eqref{gap} failed, \eqref{stiels} at criticality would give a sequence $R\to\infty$ with $s(R)\to0$. Hence \eqref{flatfreq} holds at criticality. Now $M=\Fc(e_1/R)\as X_R\to\infty$. The reciprocal argument in Lemma~\ref{rigid} applies, including at zero by Section~\ref{criticaldensity}. Its Fourier argument remains valid because $\Fc$ is an integrable density with the specified Fourier coefficients. Thus \eqref{mulimit} holds with $w=M/R^3\as g_R$. Lemma~\ref{linelemma} gives vanishing mass on a small ball about $e_2$. Equation \eqref{allscale} forces positive mass on the same ball. This contradiction proves \eqref{gap}. No bound on $B_R/(R^3g_R^2)$ has been assumed here.

For $R\ge r\ge R_0$, integration gives $a(R)/a(r)\le(R/r)^{-\delta}$. Use $X_R\as R^2 a(R)$ and absorb bounded initial radii to get the upper estimate of \eqref{twoscale}. Its lower estimate is \eqref{growth}. The spatial conclusions follow from \eqref{comp} and Section~\ref{lower}. Finally the existence of the axial exponent implies $a(R)=R^{-\eta+o(1)}$ by \eqref{comp} and fixed-ratio comparisons. The logarithmic mean in the theorem equals $\log(a(1)/a(R))/\log R$, as claimed.
\end{proof}

The distinction between the two slopes can be written explicitly. At criticality let $T,D$ be given by \eqref{aT}. Integration by parts yields
\[
 D(R)=\frac{2}{RT(R)}\int_1^R s(t)a(t)^2\dd t .
\]
The short argument controls this weighted average by producing \eqref{smallbubble} on any hypothetical sequence of small averages. The stronger argument supplies fourth-cumulant control even on sequences for which that bubble estimate is unavailable.
% --- end conclusions ---
% --- regular ---
\section{Correlation functions away from coincidences}\label{regular}

For this section and Sections~\ref{ordered}--\ref{angular} allow the inverse temperature $\beta_R$ to vary as in Theorem~\ref{density}. The elementary estimates \eqref{mms} and \eqref{slide} are valid throughout $0\le\beta_R\le\crit$ by the fixed-site limit. In particular for $x\ne0$,
\begin{equation}\label{roughspatial}
 \frac{G_{\beta_R}(x)}{w_R}\le C\begin{cases}
 (R/|x|)^3 & |x|\le R,\\
 R/|x| & |x|\ge R .
 \end{cases}
\end{equation}
For the first line it suffices that $X_{\beta_R,|x|}\le X_{\beta_R,R}$. For $k\ge2$ put
\[
 \Omega_k=\{\mathbf u=(u_1,\ldots,u_k)\in(\R^3)^k:\ u_i\ne u_j\ \text{for }i\ne j\},
 \qquad P_{k,R}(\mathbf x)=w_R^{-k/2}\av{\prod_{i=1}^k S_{x_i}}_{\beta_R}
\]
for lattice configurations $\mathbf x$. Write $p_{k,R}(\mathbf u)=P_{k,R}(\lfloor R\mathbf u\rfloor)$, with componentwise floors. Odd moments vanish. Here and below, a density at separated points describes a moment distribution. No single spin at a continuum point is defined as a random variable.

\subsection{A moving group of spins}

Let $N$ be a coordinate unit vector or $e_i+e_j$ with $i\ne j$, and let $\theta$ be reflection in $N\cdot x=c$, $c\in\Z$. Denote by $\tau_z$ the operation of adding $z$ to every spin location in an observable. For real local observables $U,V$ supported on $N\cdot x\le c$, let $\norm U_\theta^2=\av{U\,\theta U}_{\beta_R}$.

\begin{lem}\label{cross}
There is a signed measure on $[0,1]$ such that
\begin{equation}\label{crossmeasure}
 \av{(\tau_{-jN}U)\,\theta V}_{\beta_R}
  = \int_{[0,1]}\lambda^j\dd\nu_{U,V}(\lambda)
  \quad (j=0,1,\ldots),\qquad
 \norm{\nu_{U,V}}_{\rm TV}\le\norm U_\theta\norm V_\theta.
\end{equation}
\end{lem}
\begin{proof}
For a single observable $H$, the sequence $K_j=\av{(\tau_{-jN}H)\,\theta H}_{\beta_R}$ is bounded by $\norm H_\infty^2$. The two matrices in \eqref{hankel} with $K$ in place of $k$ are positive semidefinite by reflection in the planes at $c$ and $c+\norm N_2^2/2$. The second reflection is a lattice symmetry in both cases. The bounded-moment argument after \eqref{hankel} gives a positive measure $\nu_H$ of mass $\norm H_\theta^2$. Summability is unnecessary. Reflection by $\tau_{-jN}\theta$ interchanges the two factors and shows equality of the mixed terms on polarization. For every $t>0$ the measure
\[
 (\nu_{tU+t^{-1}V}-\nu_{tU-t^{-1}V})/4
\]
has the required moments and is unique by polynomial density. Its total variation is at most $(t^2\norm U_\theta^2+t^{-2}\norm V_\theta^2)/2$. Taking the infimum also treats zero seminorms.
\end{proof}

Consider configurations with pairwise distances at least $aR$, and a nonempty proper subset $I$ of labels such that
\begin{equation}\label{prefix}
 \min_{j\notin I}N\cdot x_j-\max_{i\in I}N\cdot x_i\ \ge aR
\end{equation}
for a fixed $a>0$. Let $v_i=N$ for $i\in I$ and $v_i=0$ otherwise. Let $A$ and $B$ be the products of the normalized spins $w_R^{-1/2}S_x$ in the first and second group. Take $c$ to be the nearest integer to the midpoint of the gap and $m=\lfloor aR/16\rfloor$. Put $U=\tau_{mN}A$ and $V=\theta B$. Their projected distances to the plane are at least $aR/4$ for large $R$. In either reflected square all spins are mutually separated by at least $c_a R$. Thus \eqref{wick}, the estimate \eqref{roughspatial} give a bound $C_{a,k}$ on the right of \eqref{crossmeasure}. The two groups within the lower half-space need not be separated from each other.

The function
\begin{equation}\label{disc}
 L_R(z)=\int_{(0,1]}\exp\big((m-Rz)\log\lambda\big)\dd\nu_{U,V}(\lambda)
 \quad (|z|<a/40)
\end{equation}
is holomorphic and bounded by $C_{a,k}$. The exponent has positive real part. At $z=h/R$ in this disk, $h$ an integer of either sign, it gives $P_{k,R}(\mathbf x+h v)$. The Cauchy estimate gives
\begin{equation}\label{lips}
 |P_{k,R}(\mathbf x+h v)-P_{k,R}(\mathbf x)|\le C_{a,k}|h|/R
 \qquad(|h|/R<a/80).
\end{equation}
Translating all labels has zero cost.

\subsection{Continuity including equal projections}

We first show that for any sequences $\mathbf x_R/R,\mathbf y_R/R\to\mathbf u\in\Omega_k$ the difference $P_{k,R}(\mathbf x_R)-P_{k,R}(\mathbf y_R)$ tends to zero. Count the equalities $(u_i)_j=(u_l)_j$ over pairs of labels $i<l$ and axes $j$. If the count is zero, order the labels on each axis. For each such order, the translations of the successive prefixes along that axis, including the full set, form an integer basis for the corresponding coordinate displacements. Indeed each individual displacement is a difference of consecutive prefix displacements. A bounded number of moves of length $o(R)$ connects the configurations and preserves a fixed fraction of all gaps. Apply \eqref{lips}.

If two labels have the same $j$-coordinate, they differ in some $i$-coordinate. Their projections on $N=e_i+e_j$ differ. Choose an open gap between consecutive distinct projections separating these labels, and take $I$ on the lower side. For every sufficiently small $t>0$, $\mathbf u+t v$ loses at least this one coordinate equality and gains none. Apply the same $\lfloor tR\rfloor v$ move to both configurations. By induction the difference at the moved configurations tends to zero. The original difference has limsup in absolute value at most $C_{\mathbf u,k} t$ by \eqref{lips}. Send $t$ to zero.

The kernels are bounded on each compact subset of $\Omega_k$ for large $R$, by \eqref{wick} and \eqref{roughspatial}. The sequential assertion implies a uniform modulus up to errors tending to zero on each compact set, by contradiction and compactness. Convergence on a countable dense set therefore gives locally uniform convergence after extraction, with continuous limit $P_k$. This argument permits arbitrary lattice approximations to any separated configuration.

\subsection{Joint real analyticity}

For every strict cut \eqref{prefix} at a continuum configuration (with $R=1$), the restriction of $P_k$ to $\mathbf u+zv$ extends holomorphically to a disk about zero. The radius and bound can be taken uniform for real base points in a neighbourhood. Indeed use \eqref{disc} with a smaller gap, then normal families. The lattice samples and \eqref{lips}, or the derivative bound inside the disk, identify the real restriction. Uniqueness and the same normal-family argument give continuous dependence on the real base point for complex $z$ on smaller disks.

We include the analytic step needed when projections agree. On a real box rescaled to $[-1,1]^d$ use the tensor products of $T_n(s)=\cos(n\arccos s)$ as a basis. Coefficients are cosine integrals with normalization at most $2^d$ against product probability measure in the angles. A function bounded by $M$ with a holomorphic extension in each one variable to a fixed Bernstein ellipse of parameter $\rho>1$, uniformly for the other variables real, has coefficients satisfying
\begin{equation}\label{cheb}
 |b_{\mathbf l}|\le 2^d M \rho^{-\max_i l_i}
 \qquad (\mathbf l\in\{0,1,\ldots\}^d).
\end{equation}
Here we take an ellipse strictly inside the available domain. In a coordinate of largest index, shift the Fourier integral to $|\zeta|=\rho$ using $s=(\zeta+\zeta^{-1})/2$. Conversely, a bound of this form gives normal convergence on a product of ellipses of parameter $\rho'>1$ with $(\rho')^d<\rho$, since $|T_n|\le(\rho')^n$ there. The sum agrees on the box with the original continuous function by uniqueness of its cosine coefficients.

At configurations with no coordinate equalities, use the prefix basis and a sufficiently small box in that basis. The one-variable extensions just proved give \eqref{cheb} in dimension $3k$. For a configuration with equalities, choose the same $v$ as in the continuity proof and a real linear complement $Y$ to its span. Write
\[
 H(y,t)=P_k(\mathbf u+y+tv),\qquad y\in Y.
\]
For $y$ in a small real box centred at zero, $H$ is uniformly bounded and holomorphic in $|t|<r$ and continuous in $y$. Its Chebyshev coefficients in $y$ are bounded holomorphic functions $b_{\mathbf l}(t)$ by integration. Choose $0<t_0<r/5$ with fewer equalities at $\mathbf u+t_0v$. By induction, near $(0,t_0)$ there is a joint holomorphic extension. Shrink the real $y$-box, defining its coefficients on this smaller box, and choose $0<r_0<t_0$ so that \eqref{cheb} holds uniformly on $|t-t_0|\le r_0$. The two extensions agree for real $y$ by one-variable uniqueness. On $|t-t_0|\le3t_0$ the coefficients are bounded independently of $\mathbf l$. Hadamard's three-circles theorem on the concentric disks gives \eqref{cheb} on $|t-t_0|\le2t_0$ with $\rho$ replaced by
\[
 \rho^{\,\log(3/2)/\log(3t_0/r_0)}>1 .
\]
The series now gives a joint extension near $(0,0)$. This proves the induction.

\subsection{Moment measures and contact terms}\label{contact}

The proof of \eqref{fieldbound} also holds with $\Phi_{\beta_R,R}$ in place of $\Phi_R$. The covariance row sum in each block is at most $C X_{\beta_R,R}$ by \eqref{slide}, uniformly in the temperature. The tightness and uniform integrability argument following \eqref{fieldbound} applies unchanged, without the lower bound on a fourth cumulant.

On a field-convergent sequence define positive locally finite measures
\begin{equation}\label{momentmeasure}
 M_{k,R}=R^{-3k}\sum_{\mathbf x\in(\Z^3)^k}P_{k,R}(\mathbf x)\,
                       \delta_{\mathbf x/R}.
\end{equation}
Their integrals against products of compact smooth tests are the moments of the tested fields. A product of nonnegative smooth majorants bounds the masses of compact sets uniformly. Hence they converge vaguely to the unique measures $M_k$ determined by the limiting moments, by uniform integrability and density of finite sums of products on compact boxes. Put $M_0=1$. Translation invariance passes to the limit by approximating any common translation by a vector in $R^{-1}\Z^3$ and using uniform continuity of compact tests. Signed coordinate permutations also pass to the limit.

On $\Omega_k$ every locally uniform subsequential limit of the kernels is the density of $M_k$, by Riemann sums. Continuous densities there are unique, so the locally uniform convergence holds along the original field-convergent sequence. The measures with densities $p_{k,R}$ have the same vague limit as \eqref{momentmeasure}, since replacing a point by the uniform distribution on its mesh cell changes compact test integrals by $o(1)$.

We record exactly what a diagonal can carry. Let $E_{ij}=\{u_i=u_j\}$, and write $\iota(x)=(x,x)$. By translation invariance and local finiteness
\[
 M_2|_{E_{12}}=c_{\rm d}\,\iota_\#(\dd^3x),\qquad c_{\rm d}\ge0 .
\]
For each even $k\ge2$, with the labels placed in the relevant slots, we claim
\begin{equation}\label{contacteq}
 M_k|_{E_{ij}}=c_{\rm d}\,\iota_\#(\dd^3x)\otimes M_{k-2}.
\end{equation}
Indeed, at the lattice level ferromagnetic monotonicity of products and the first pairing step of \eqref{wick} give
\begin{equation}\label{partner}
 0\le M_{k,R}-M_{2,R}^{ij}\otimes M_{k-2,R}^{\widehat{ij}}
 \le\sum_{\pi:\,\{i,j\}\notin\pi}
                 \bigotimes_{\{a,b\}\in\pi}M_{2,R}^{ab}.
\end{equation}
Here the superscripts specify labels and $\widehat{ij}$ omits the indicated pair. The lower bound is $G(A\triangle B)\ge G(A)G(B)$. For the upper bound, choose the partner of $i$ first, keep the term with partner $j$ unexpanded, and bound the others by pairings. All products in \eqref{partner} use disjoint sets of variables, so the inequalities pass to the vague limit.

On a fixed compact box the projection of the restriction of $M_2$ onto either coordinate is dominated by $C_{\rm box}\dd^3x$. This follows before taking the limit from the row sum bound $C_{\rm box}X_{\beta_R,R}$ and then by Riemann sums with a continuous majorant for the other coordinate. In each product on the right of \eqref{partner} the labels $i,j$ belong to separate factors. Consequently this product gives zero mass to $E_{ij}$. Restricting the limiting inequality to $E_{ij}$ gives \eqref{contacteq}, also on intersections with other diagonals.

\paragraph{The critical case.}
Only here in this section do we use the stronger estimates of Sections~\ref{planes}--\ref{conclusions}. With $\beta_R=\crit$ the bounds \eqref{growth} and \eqref{comp} imply on compact boxes, almost everywhere,
\begin{equation}\label{wicklimit}
 |p_{k,R}(\mathbf u)|\le C_{k,\mathrm{box}}
   \sum_{\pi}\prod_{\{i,j\}\in\pi}|u_i-u_j|^{-2+\gamma}.
\end{equation}
Indeed $R|u_i-u_j|\le 1+|\lfloor Ru_i\rfloor-\lfloor Ru_j\rfloor|$. The majorant is integrable since the pairs use disjoint variables. Dominated convergence shows that $M_k$ is absolutely continuous, with no diagonal terms. The limiting two-point density is strictly positive at distinct points by \eqref{comp}. Passing \eqref{twoR} to the limit after division by $g_R^2$ proves \eqref{continuumJ}.
% --- end regular ---
% --- ordered ---
\section{Bounds at complex ordered times}\label{ordered}

The rest of the proof concerns rotations. The issue is raised for higher correlations in \cite[Section 7, question 2]{Q}. Fix a field-convergent subsequence throughout. The same densities $P_k$ are used at all orders. Write $P_0=1$, $P_1=0$ and $P(C)$ for $P_{\# C}$ on an ordered list $C$ of distinct points. For a unit vector $n$ parallel to a coordinate axis or a face diagonal use coordinates $(x,y)\in\R\times n^\perp$, where $x$ is the signed distance along $n$. Denote reflection $x\mapsto-x$ by $\rho$.

Define the envelope
\begin{equation}\label{exponentp}
 \lambda=3/2,\qquad
 p(r)=\begin{cases}
 r^{-2\lambda}&0<r\le1,\\
 r^{-1}&r>1 .
 \end{cases}
\end{equation}
By \eqref{roughspatial} and passage to the limit,
\begin{equation}\label{pairenv}
 0\le P_2(u,v)\le C p(\norm{u-v}_2).
\end{equation}
The short-distance estimate is used only away from coincidences. We use \eqref{wick} in the limit at every even order.

\subsection{The reflection space and one insertion}

Form the complex linear span of symbols $[C]$ for finite lists in $x>0$, including the empty list $\Omega$. Give it the sesquilinear form
\begin{equation}\label{gram}
 \langle [C],[D]\rangle=P(\rho C,D),
\end{equation}
conjugate linear in the first entry. This form is positive semidefinite. Indeed, approximate any finite family of lists by lattice configurations in the same half-space, normalize each spin by $w_R^{-1/2}$, apply \eqref{rp} and take the limit by Section~\ref{regular}. Reflection across this plane preserves the lattice. No point on the reflected side can coincide with one on the original side. We quotient by null vectors and complete.

Translation $T_s[C]=[C+sn]$ for $s\ge0$ is symmetric by translation invariance. It preserves null vectors since $\norm{T_s U}^2=\langle U,T_{2s}U\rangle$. The sequence $\norm{T_s^j U}^2$ for a fixed finite linear combination $U$ is bounded in $j$ by \eqref{pairenv} and the pairing bound. Within lists distances stay fixed and across the plane the normal gaps only increase. The sequence is log-convex by symmetry and Cauchy--Schwarz. Thus $T_s$ is a contraction, and $T_s=T_{s/2}^2$ is positive. Continuity of the densities gives strong continuity first on the span and then on the completion. The semigroup has the holomorphic contraction extension
\[
 T_z=\int_{(0,1]} t^z\dd E_{T_1}(t),\qquad \Re z>0,
\]
where $E_{T_1}$ denotes the spectral resolution. This agrees at positive rational times by uniqueness of positive roots, hence at all positive real times. The operators fix $\Omega$.

For $0<a\le1$ and $y\in n^\perp$ put
\[
 A_{a,y}[C]=[(an+y,C+2an)] .
\]
The notation inserts one point at distance $a$ and shifts the original list by $2a$. Translation by $2an$ in the scalar product shows symmetry. As before $\norm{A_{a,y}U}^2=\langle U,A_{a,y}^2U\rangle$ proves that null vectors are preserved.

\subsection{Spectral truncation of an insertion}

The large-distance power in \eqref{exponentp} produces a logarithm in a row sum. This is why we first truncate the insertion. A moment estimate will give an error small enough to continue in all time gaps at once.

\begin{lem}\label{insert}
Write $A=A_{a,y}$. For $0<a\le1$, let $C$ be a list of $l$ points whose normal coordinates are at least $a$ and whose pairwise Euclidean distances are at least $a$. For every integer $m\ge1$,
\begin{equation}\label{insertion}
 \norm{A^m[C]}\le C_l a^{-l\lambda}(m+1)^l
       \left(C_0 a^{-\lambda}\sqrt{\log(m+2)}\right)^m .
\end{equation}
There are bounded operators $A^{[M]}$ for integers $M\ge M_0$ with $\norm{A^{[M]}}\le M a^{-\lambda}$ and
\begin{equation}\label{tailins}
 \norm{(A-A^{[M]})[C]}\le C_l a^{-(l+1)\lambda}\exp(-\exp(c M^2)).
\end{equation}
All constants are independent of the locations, $a$, and $y$. The same statements hold for the empty list.
\end{lem}

\begin{proof}
In $\norm{A^m[C]}^2=\langle[C],A^{2m}[C]\rangle$ the two exterior lists of $l$ points enclose $2m$ interior points in arithmetic progression with spacing $2a$. Pair the exterior points first in \eqref{wick}. There are at most $(2m+2l)^{2l}$ choices. If $2r$ interior points are used, $l+r$ edges have been paired, costing at most $(C a^{-2\lambda})^{l+r}$ by \eqref{pairenv} and the separations. For an unpaired interior point, the sum of weights over its possible interior partners is at most
\[
 2C\sum_{j=1}^{2m} p(2ja)
 \le C'\left(a^{-2\lambda}+a^{-1}\log(m+2)\right)
 \le C'' a^{-2\lambda}\log(m+2).
\]
Choose the first unpaired point at each step. By induction the remaining pairings cost at most this last bound to the power $m-r$. Taking square roots gives \eqref{insertion}.

For clarity we specify the operator truncation. The symmetric operator on the invariant dense span is closable. Let $B$ be its closure, and let $|B|=(B^*B)^{1/2}$ be its positive modulus. On the original span $B^*B=A^2$, since $B^*$ extends $A$. This equality can be iterated on the span. In particular the $2m$th moment of the spectral measure of $|B|$ at $[C]$ equals $\norm{A^m[C]}^2$. Put
\[
 A^{[M]}=B\ind_{[0,M a^{-\lambda}]}(|B|).
\]
The spectral theorem for $B^*B$ and $\norm{BU}=\norm{|B|U}$ on its form domain give the claimed operator norm and
\[
 \norm{(A-A^{[M]})[C]}\le (M a^{-\lambda})^{1-m}\norm{A^m[C]} .
\]
No choice of self-adjoint extension of $A$ is needed. Choose $m=\lfloor\exp(c_1 M^2)\rfloor$ with $c_1$ small enough that $C_0\sqrt{\log(m+2)}\le M/2$ for large $M$. The remaining factor $M(m+1)^l2^{-m}$ is at most $C_l\exp(-\exp(c M^2))$ for a smaller $c>0$. This proves \eqref{tailins}.
\end{proof}

\subsection{Several times at once}

\begin{prop}\label{tube}
Let $k\ge2$. Fix arbitrary real $y_1,\ldots,y_k\in n^\perp$ and a strict ordering of the real normal coordinates. The function
\[
 (x_1,\ldots,x_k)\longmapsto P_k(x_1 n+y_1,\ldots,x_k n+y_k)
\]
extends holomorphically to the domain where the real parts of the $x_i$ have that order. Write $\Delta_j$ for successive differences in increasing order of real parts and put
\[
 d=\min_j\Re\Delta_j,\qquad \tau=\min_j\frac{\Re\Delta_j}{|\Delta_j|},\qquad b_k=k\lambda=3k/2 .
\]
For every $\zeta>0$ the extension satisfies
\begin{equation}\label{tubebound}
 |P_k|\le C_{k,\zeta}(1+d^{-b_k})\tau^{-\zeta}.
\end{equation}
The constant is independent of the transverse coordinates, the order and the imaginary parts. The extension is continuous in the real transverse coordinates.
\end{prop}

\begin{proof}
Relabel so $\Delta_j=x_{j+1}-x_j$. First take real gaps $>2a$, $0<a\le1$. With $A_i=A_{a,y_i}$ and $z_j=\Delta_j-2a$, the expression
\begin{equation}\label{several}
 \langle\Omega,A_1 T_{z_1} A_2 T_{z_2}\cdots T_{z_{k-1}} A_k\Omega\rangle
\end{equation}
gives the desired value, since the inserted points have the specified gaps and a common translation has no effect. All operations for these real arguments preserve the original span. Replace each $A_i$ by $A_i^{[M]}$ and denote the resulting function by $F_M(z)$. It is holomorphic for $\Re z_j>0$ and bounded there by $M^k a^{-b_k}$.

On the positive real axes perform the replacements in order from left to right. At the $i$th replacement the vector on the right is still a single list of length $l=k-i$ satisfying the separation conditions of Lemma~\ref{insert}. On the left the norm cost is at most $(M a^{-\lambda})^{i-1}$. Thus the absolute difference from \eqref{several}, uniformly over all positive real $z_j$, is bounded by
\[
 C_k (M+1)^k a^{-b_k}\exp(-\exp(c M^2)).
\]
The same estimate with a changed constant holds for $F_{M+1}-F_M$. On the product of half-planes the latter difference has the bound $C_k(M+1)^k a^{-b_k}$.

For complex $z_j$ in those half-planes write $\alpha_j=\arg z_j\in(-\pi/2,\pi/2)$ and apply Hadamard's three-lines theorem to the difference at the arguments
\[
 z_j(q)=|z_j|\exp(i q\alpha_j)
\]
as a function of one complex parameter $q$. On $\Re q=0$ all the arguments are positive real numbers. On $0\le\Re q\le L<\pi/(2\max_j|\alpha_j|)$ they remain in the half-planes. Take $L>1$, evaluate at $q=1$, then let $L$ increase to the indicated endpoint. With $\rho=1-(2/\pi)\max_j|\alpha_j|$ this gives
\[
 |F_{M+1}(z)-F_M(z)|\le C_k (M+1)^k a^{-b_k}
             \exp(-\rho\exp(c M^2)).
\]
The real case $\rho=1$ is already available. This proves normal convergence on compact subsets. Using $e^{-s}\le C_\zeta s^{-\zeta}$ and summing the differences, including the initial term, bounds the limit by $C_{k,\zeta} a^{-b_k}\rho^{-\zeta}$ for every $\zeta>0$.

The limits at different $a$ agree on overlaps by uniqueness on real open sets. For the estimate at a given point take $a=\min(1,d/4)$. Then $\Re z_j\ge\Re\Delta_j/2$ and $|z_j|\le 2|\Delta_j|$, so $\rho\ge c\tau$. This proves \eqref{tubebound}. Normal families, continuity for real times and uniqueness give the claimed continuous dependence on real transverse positions.
\end{proof}

\begin{rem}[Simpler construction at criticality]\label{boundedins}
If one uses Theorem~\ref{slope}, the truncations can be omitted at criticality. In \eqref{exponentp} one can then take $\lambda=1-\gamma/2$ and replace the large-distance power by $r^{-1-\delta}$. The infinite row sum $\sum_{j\ge1}p(2ja)$ is now $O(a^{-2\lambda})$. The proof of \eqref{insertion} gives $\limsup_m\norm{A^m U}^{1/m}\le C a^{-\lambda}$ for every finite linear combination $U$, since the exterior points of a fixed list cost only a fixed constant and a polynomial in $m$. For each fixed $a$ those constants may depend on the list. Symmetry gives log-convexity and hence $\norm{AU}\le\norm U^{1-1/m}\norm{A^m U}^{1/m}$. Thus $A$ extends to a bounded operator of norm at most $C a^{-\lambda}$. Using it directly in \eqref{several} gives \eqref{tubebound} with $b_k=k(1-\gamma/2)$ and $\zeta=0$. The truncation proof above keeps the rotation argument independent of the strict power results.
\end{rem}
% --- end ordered ---
% --- angular ---
\section{Rotational invariance of all moments}\label{angular}

Let $O_\theta$ rotate the first two coordinates by $\theta$ and leave the third fixed. We use two steps. A complex-angle estimate first bounds the number of angular Fourier modes by a quantity linear in the number of insertions. Reflection positivity then makes the largest possible frequency a convex sequence in the order of the moment. The quarter-turn lattice symmetry makes any nonzero increase in this sequence too large to sustain.

\subsection{Finitely many angular frequencies}\label{finitefreq}

\begin{prop}\label{band}
For each $k\ge2$ and $\mathbf u\in\Omega_k$ the real function $\theta\mapsto P_k(O_\theta\mathbf u)$ is a trigonometric polynomial with frequencies in
\begin{equation}\label{frequencies}
 \mathcal I_k=\{m\in4\Z:\ |m|\le b_k\},\qquad b_k=k\lambda=3k/2 .
\end{equation}
\end{prop}
\begin{proof}
We first work in an open set of configurations. We adapt the logarithmic Gaussian average and overlapping complex-angle charts of Qiu \cite[Section 4.2]{Q}. Here we average the lengths of the $k-1$ consecutive horizontal displacements \emph{independently}. This allows a single normal ordering to control a full open set.

Fix $0<\omega<\pi/8$. Use translation invariance to set the first horizontal position to zero. Let the horizontal increments from label $j$ to label $j+1$ be
\begin{equation}\label{cone}
 e^{v_j}(\cos\phi_j,\sin\phi_j),\qquad |\phi_j|<\omega,\qquad 1\le j<k.
\end{equation}
Keep the heights arbitrary and fixed. Write $\mathbf u(v)$ for this configuration. For $a\in\R^{k-1}$ and $\sigma>0$ put
\begin{equation}\label{logav}
 \Psi(\theta)=\int_{\R^{k-1}} P_k(O_\theta\mathbf u(v))
                    \prod_{j=1}^{k-1}\big[\gamma_\sigma(v_j-a_j)\dd v_j\big] ,
\end{equation}
where $\gamma_\sigma$ is the centred Gaussian density of variance $\sigma^2$. For real $\theta$ the integral converges. Indeed Euclidean distances between distinct points are bounded below by $\cos(\omega)\min_j e^{v_j}$, so \eqref{pairenv} and the pairing bound give a majorant $C_k(1+\sum_j e^{-b_k v_j})$ before the Gaussian factors. The function has period $\pi/2$ by cubic symmetry.

\paragraph{Charts and ordering.}
Take $\alpha=0$ or $\pi/4$, and use the horizontal orthonormal frame $n_\alpha=(\cos\alpha,\sin\alpha)$, $n_\alpha^\perp=(-\sin\alpha,\cos\alpha)$. The vertical coordinate is left unchanged. With $u_j=\theta+\phi_j-\alpha$, consider the vertical strips
\begin{equation}\label{strips}
 l\pi/2+\omega<\Re(\theta-\alpha)<(l+1)\pi/2-\omega,\qquad l\in\Z .
\end{equation}
In each strip all $\Re u_j$ lie in the same open quadrant. Let $\epsilon$ be the common sign of $\sin(\Re u_j)$ and $s_j=\epsilon\sin u_j$. Then $\Re s_j>0$, so use $|\Im\log s_j|<\pi/2$. On the real interval set $w_j=v_j+\log s_j$. The rotated increments in this frame are exactly
\begin{equation}\label{increments}
 \Delta x_j=\epsilon e^{w_j}\cot u_j,\qquad
 \Delta y_j=\epsilon e^{w_j}.
\end{equation}
In particular the sign in the first formula is retained in every quadrant. For complex $\theta$ in the strip and real $w_j$ the transverse positions stay real. Since
\[
 \Re\cot u_j=\frac{\sin(2\Re u_j)}{2|\sin u_j|^2},
\]
the real parts of the normal increments all have one sign, so the normal coordinates are strictly ordered, possibly in reverse. The ratio $\tau$ in Proposition~\ref{tube} is
\begin{equation}\label{angularratio}
 \tau=\min_j\frac{|\Re\cot u_j|}{|\cot u_j|}
      =\min_j\frac{|\sin(2\Re u_j)|}{|\sin(2u_j)|}.
\end{equation}
It is independent of $w$ and bounded away from zero on compact subsets of the strip.

Let $\mathcal H_\alpha(w,\theta)$ denote the extension of the density at the configuration with increments \eqref{increments} and the original heights, given by Proposition~\ref{tube} in this order. The expression
\begin{equation}\label{chart}
 \int_{\R^{k-1}}\mathcal H_\alpha(w,\theta)
            \prod_{j=1}^{k-1}\big[\gamma_\sigma(w_j-a_j-\log s_j)\dd w_j\big]
\end{equation}
is holomorphic in the strip. Indeed on compact subsets \eqref{tubebound} bounds the first factor by $C(1+\sum_j e^{-b_k w_j})$ and the other factors have Gaussian decay. The real change of variables identifies it with \eqref{logav} on the corresponding real interval. The two families of strips cover the plane since $\omega<\pi/8$. Each nonempty overlap contains a real interval. The extensions therefore glue to an entire function, still of period $\pi/2$.

\paragraph{Growth and removal of the averages.}
The absolute value of each complex Gaussian in \eqref{chart} is bounded by the real Gaussian centred at $a_j+\log|s_j|$ times $\exp(\pi^2/(8\sigma^2))$. The smallest normal gap is $\min_j e^{w_j}|\Re\cot u_j|$. Bound its negative power by a sum of the corresponding negative powers, and integrate. This gives
\[
 |\Psi(\theta)|\le C_{a,\sigma,k,\zeta}\tau^{-\zeta}\left(
     1+\sum_j \big(|\sin u_j|\,|\Re\cot u_j|\big)^{-b_k}\right).
\]
Choose the chart for which $\Re(\theta-\alpha)$ has distance at least $\pi/8$ from $(\pi/2)\Z$. Then all $|\sin(2\Re u_j)|$ are at least $\sin(\pi/4-2\omega)>0$. Hence $\tau\ge c_\omega e^{-2|\Im\theta|}$ by \eqref{angularratio}. Since $|\sin u_j|\,|\Re\cot u_j|=|\sin(2\Re u_j)|/(2|\sin u_j|)$, for every $\zeta>0$
\begin{equation}\label{anglegrowth}
 |\Psi(\theta)|\le C_{a,\sigma,k,\omega,\zeta}e^{(b_k+2\zeta)|\Im\theta|}.
\end{equation}
For $m\in4\Z$ with $|m|>b_k$ choose $2\zeta<|m|-b_k$ and shift the Fourier integral for the coefficient of $e^{im\theta}$ by $-it\operatorname{sgn}m$. Periodicity cancels the vertical sides and \eqref{anglegrowth} gives a bound $C\exp((b_k+2\zeta-|m|)t)$ for every $t>0$. The coefficient vanishes.

As $\sigma\downarrow0$, the real-axis majorant after \eqref{logav}, with $v_j=a_j+\sigma z_j$, gives dominated convergence against standard Gaussians, also in the angle integral. Hence the density at $\mathbf u(a)$ has only the frequencies \eqref{frequencies}. This holds throughout the open set \eqref{cone}, allowing arbitrary common horizontal translation.

\paragraph{All configurations.}
Let $M=\lfloor b_k\rfloor$, $L=2M+1$ and $\theta_j=2\pi j/L$. Define
\begin{equation}\label{coef}
 c_{k,m}(\mathbf u)=L^{-1}\sum_{j=0}^{L-1} e^{-im\theta_j}
                  P_k(O_{\theta_j}\mathbf u),\qquad m\in\mathcal I_k .
\end{equation}
These functions are real analytic on $\Omega_k$. On the open set just considered, discrete Fourier inversion gives
\begin{equation}\label{trig}
 P_k(O_\theta\mathbf u)=\sum_{m\in\mathcal I_k}c_{k,m}(\mathbf u)e^{im\theta}.
\end{equation}
For every fixed real $\theta$ both sides are real analytic in the configuration, and $\Omega_k$ is connected. Indeed one can move labelled points successively through the complement of finitely many points via distinct intermediate locations. The identity extends to all of $\Omega_k$.
\end{proof}

\subsection{A convexity inequality from reflection positivity}\label{convex}

For even $k$ let $D_k$ be the largest absolute frequency having a coefficient in \eqref{trig} nonzero somewhere, with $D_0=0$. An identically constant angular dependence gives $D_k=0$. Thus $D_k\in4\Z_{\ge0}$ and $D_k\le k\lambda$. In formulas involving a list of odd length all coefficients are understood as zero, and for the empty list just the constant coefficient one is used.

\begin{lem}\label{complexgram}
Let $\rho$ reflect in the plane $x_1=0$. For any finite collection of distinct-point lists $C_i$ in $x_1>0$, the matrix
\begin{equation}\label{igr}
 \left(\sum_m c_{k_{ij},m}(\rho C_i,C_j)e^{-mt}\right)_{i,j},
 \qquad k_{ij}=\#C_i+\#C_j ,
\end{equation}
is positive semidefinite for every real $t$. The empty list is allowed.
\end{lem}
\begin{proof}
An analytic continuation of a nonnegative scalar function need not stay nonnegative. We use positivity of the full kernel in two independent real angles. For small real $u,v$, let
\[
 K_0(i,u;j,v)=P(\rho O_u C_i,O_v C_j).
\]
For all the lists these rotations stay in their half-space before reflection. Thus $K_0$ is a positive semidefinite kernel by \eqref{gram}, meaning that every finite matrix of its values with the same arguments for rows and columns is positive semidefinite. Since $\rho O_u=O_{-u}\rho$, put
\[
 h_{ij,m}(z)=c_{k_{ij},m}(O_{-z}\rho C_i,O_z C_j).
\]
By real analyticity there is an $r>0$ such that these finitely many functions extend holomorphically to $|z|<4r$ and all initial real rotations of size $<r$ stay on the indicated sides. Factoring the common angle $(v-u)/2$ in \eqref{trig} gives the $t=0$ member of the family
\begin{equation}\label{kt}
 K_t(i,u;j,v)=\sum_m h_{ij,m}\big((u+v)/2\big)
           \exp\big(im(v-u)/2-mt\big),\qquad |u|,|v|<r .
\end{equation}
At every pair of real centres in this interval there is a complex bidisk of radii $r$ for this formula, independently of $t$.

Suppose $K_t$ is a positive semidefinite kernel on the real interval. For any finite selection of arguments, the block matrix with entries
\[
 \partial_u^a\partial_v^b K_t(i,u;j,v),\qquad 0\le a,b\le M,
\]
indexed by the arguments and derivative orders, is positive semidefinite. Indeed take real finite differences, applying the same linear combinations to the row and column arguments, and pass to the limit. For real $|s|<r$ contract the column indices with $(is)^b/b!$ and the rows with their conjugates $(-is)^a/a!$. Each such compression is positive semidefinite. As $M\to\infty$ the double Taylor sums converge to
\[
 K_t(i,u-is;j,v+is)=K_{t+s}(i,u;j,v).
\]
The equality follows because the sum of the angles is unchanged. This proves positivity at $t+s$ on the \emph{same} real interval. Iteration gives every real $t$ in finitely many steps. Take $u=v=0$ to obtain \eqref{igr}. Only the finite trigonometric coefficients are evaluated at imaginary angle in \eqref{igr}. No global extension of $P_k$ to complex configurations has been assumed.
\end{proof}

\begin{prop}\label{convexity}
For all nonnegative integers $p,q$ with $p+q$ even,
\begin{equation}\label{convexD}
 2D_{p+q}\le D_{2p}+D_{2q}.
\end{equation}
\end{prop}
\begin{proof}
Take a configuration which splits into $p$ points on the left and $q$ points on the right of the plane. Use its reflected left list and its right list in \eqref{igr}. The off-diagonal entry is the finite exponential sum with the coefficients of this configuration. The two diagonal entries are bounded by constants times $e^{D_{2p}|t|}$ and $e^{D_{2q}|t|}$. The squared modulus of the off-diagonal entry is at most their product. Sending $t$ to both ends of the real line excludes every frequency of absolute value greater than $(D_{2p}+D_{2q})/2$. The extremal exponential cannot cancel with lower ones.

For an arbitrary configuration with distinct first coordinates, translate so exactly $p$ points are on the left, and reorder the labels. Translations and permutations leave all angular coefficients unchanged, since the rotated translation is again a common translation. Such configurations are dense, so continuity of \eqref{coef} gives \eqref{convexD}.
\end{proof}

\begin{proof}[Proof of the rotation assertion]
Take $p=j-1$ and $q=j+1$ in \eqref{convexD}. The sequence $D_{2j}$ has nondecreasing first differences. If any term were positive, its first positive term would be at least four and every subsequent increment would be at least four. This contradicts $D_{2j}\le2j\lambda=3j$. Hence all $D_{2j}$ vanish. Odd moments vanish by spin flip. Coordinate permutations now give rotations in every coordinate plane. These generate $\mathrm{SO}(3)$, and the lattice reflections give all of $\mathrm O(3)$.

It remains to account for possible mass at coincidences. By \eqref{contacteq} and induction on $k$, the restriction of $M_k$ to each $E_{ij}$ is invariant under simultaneous orthogonal transformations. Enumerate the finitely many pair diagonals and remove from each the preceding ones. Each resulting set is invariant, so the sum of the restricted measures on this disjoint union is invariant too. This proves the assertion on the entire space, since the density off the diagonals is already invariant.

Thus all moments of compactly tested fields are unchanged by rigid motions. For each real test, \eqref{fieldbound} implies $\E\cosh(t\Phi(f))\le\exp(C p(f)^2t^2/2)$ for the limiting field $\Phi$ and every $t\in\R$, where $p(f)$ is the Schwartz seminorm used there. The moments determine the one-dimensional law. Apply this to linear combinations of tests and then use continuity on Schwartz space. Equality of characteristic functionals gives equality of the field laws \cite[Theorem 2.3]{BDW}. This proves Theorem~\ref{density}.
\end{proof}
% --- end angular ---
% --- dilation ---
\section{What is uniform and what would require uniqueness}\label{dilation}

\subsection{A statement directly on the lattice}

As a consequence of Theorem~\ref{density}, let $K$ be any compact subset of $\Omega_k$ and write $p_{k,R,\beta}$ for the step kernel of Section~\ref{regular} at inverse temperature $\beta$. Then
\begin{equation}\label{uniformrotation}
 \lim_{R\to\infty}\ \sup_{\substack{0\le\beta\le\crit,\ \mathbf u\in K\\O\in\mathrm O(3)}}
 |p_{k,R,\beta}(O\mathbf u)-p_{k,R,\beta}(\mathbf u)|=0 .
\end{equation}
Indeed a violating sequence would have a field-convergent subsequence. The union of the rotated copies of $K$ is compact in $\Omega_k$. Local uniform convergence there and invariance of $P_k$ give a contradiction. For two points compare \cite[Corollary 4.4]{Q}.

For even $k$ and $\beta=\crit$, \eqref{uniformrotation} also holds as a relative error. Repeated application of the product lower bound from Section~\ref{binary} gives a lower bound on $p_{k,R,\crit}$ by any one normalized pairing, which is bounded below on $K$ by \eqref{comp}. For four points the same relative assertion holds for $\Jc$ by \eqref{Jdef}, uniform boundedness of the normalized pair functions on this compact set and the lower bound \eqref{allscale}. Thus one can compare rotated quartets directly, even without knowing the limiting value of any particular normalized four-point function.

\subsection{Dilation under an additional uniqueness hypothesis}

\begin{cor}\label{ifunique}
Suppose in addition that at $\crit$ all subsequential laws of $\Phi_R$ coincide. Then the exponent $\eta$ in Theorem~\ref{power} exists, $s(R)\to\eta$, and, with $\Delta=(1+\eta)/2$,
\begin{equation}\label{conditionalgrowth}
 \frac{X_{rR}}{X_R}\longrightarrow r^{2-\eta},\qquad
 P_k(r\mathbf u)=r^{-k\Delta} P_k(\mathbf u)\qquad(r>0,\ \mathbf u\in\Omega_k).
\end{equation}
In particular $P_2(0,u)=c\norm u_2^{-1-\eta}$ for $u\ne0$.
\end{cor}
\begin{proof}
Uniqueness and subsequential compactness give convergence along the full family. Put $\mu_R=X_R^{-1}\sum_x\Gc(x)\delta_{x/R}$. By Theorem~\ref{density}, on compact sets away from zero these measures converge vaguely to $P_2(0,u)\dd^3u$. The mass near zero is bounded in upper limit by $C\epsilon^{1+\gamma}$ on the cube of radius $\epsilon$ by \eqref{growth}. Hence for every $r>0$, $X_{rR}/X_R$ tends to the integral over the cube of radius $r$, whose boundary is null. This limit is positive, monotone and multiplicative by factoring ratios at an intermediate radius. It equals $r^\xi$ for a real $\xi$. Taking logarithms along doublings and using monotonicity between them gives $X_R=R^{\xi+o(1)}$. By \eqref{comp} the axial exponent exists and is $\eta=2-\xi$. Comparing the normalizations at $R$ and $rR$ in the pointwise convergence of Theorem~\ref{density} now gives \eqref{conditionalgrowth}. Rotations give the two-point formula.

To see convergence of the derivative, the densities $W_R(p)=\Fc(p/R)/X_R$ are precompact locally uniformly off zero as in Section~\ref{trace}. Every limit is the Fourier transform of $P_2(0,u)\dd^3u$, by \eqref{majorant} and the periodic tail estimate in Lemma~\ref{rigid}. It is positive, radial and homogeneous of degree $-\xi$. Hence $\Fc(te_1/R)/\Fc(e_1/R)\to t^{-\xi}$ for each $t>0$. This convergence can be differentiated at $t=1$. In \eqref{stielt} the integrand and its first two $t$-derivatives are uniformly bounded on $1/2\le t\le3/2$ for large $R$. The denominator is bounded away from zero there and $E(t/R)/E(1/R)$ has uniformly bounded first two derivatives. Uniform second-derivative control and difference quotients therefore give convergence of the first derivative at one to $-\xi$. Adding two yields the claimed limit of $s(R)$.
\end{proof}

No uniqueness hypothesis is used in Theorems~\ref{power}--\ref{density}. The obstruction that remains for \eqref{conditionalgrowth} is that rotations act within a fixed limiting law, whereas a dilation may relate two different subsequential laws.
% --- end dilation ---
% --- notes ---
\section{Provenance and scope}\label{notes}

\paragraph{Dependence on earlier arguments.}
The four-colour sign calculation, the use of a common observation site, the two-site transport inequality, and the one-bubble strategy are due to the preprint \cite{H}. These are important even for the short proof. The deletion, interpolation and prediction method in the longer proof also builds on \cite{H}. The passage from a slow-growth interval to every radius and the conclusions \eqref{allscale} and \eqref{tests} have a direct antecedent in \cite{NN}. We have rewritten the proofs and changed the treatment of the cut, the spectral limit and the interpolation errors. The two preprints are cited by version because their statements and proofs may change. We have given derivations here so that these arguments can be assessed independently of the status of those preprints.

\paragraph{What to check independently.}
The first proposed contribution is the strict power improvement of Theorem~\ref{power}. The key steps are the reciprocal on tilted slices, the use of an averaged derivative to control the bubble on the same radii, and the contradiction between a positive fourth-cumulant magnitude and a vanishing test off a line. The stronger spectral assertion \eqref{gap} uses the all-scale conclusion and hence has a longer proof. In that proof the flat cut, the pointwise predictor estimate, and the order of limits in the prediction argument are particularly relevant. The unequal-separation bound \eqref{twoR} and the statements about separated densities give further consequences.

For the rotation problem the two overlapping charts and the use of a logarithmic Gaussian average come from \cite{Q}. The argument here uses a bounded approximation to a spin insertion and applies independent Gaussian averages to successive displacements in an open set. It then uses joint real analyticity to transfer the frequency bound to all configurations. The last step depends on reflection positivity of the entire family of moments. In particular, \eqref{convexD} compares different orders of that family. We make no claim of priority for these statements.

\paragraph{Finite checks.}
A separate supplement contains exact integer and rational checks of some identities. For example, a direct enumeration of $62\,520\,624$ labelled colour allocations on $5\,115$ multigraphs checks the two-site switches. Spin sums on $1\,108$ graphs check deletion and the transport inequality. A separate set of $66$ graphs tests bond derivatives and prediction identities. These finite tests are not used in the proofs and do not test the limiting arguments.

\paragraph{Limitations.}
The arguments give no numerical estimate for a useful value of $\delta$. Neither existence of $\eta$ nor convergence of the full sequence of rescaled fields follows. Analyticity away from collisions does not identify a conformal field theory. The rotation argument requires no assertion of scale invariance and gives no transformation formula under inversions. This manuscript and the accompanying finite checks were generated by an AI system. They have not been independently certified or refereed.
% --- end notes ---
% --- references ---
\phantomsection
% --- end references ---
\end{document}